\documentclass[10pt,twocolumn,letterpaper]{article}
\usepackage[top=0.95in,bottom=1.0in,left=0.82in,right=0.82in,columnsep=0.3in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{titlesec}
\usepackage{caption}
\usepackage[hyphens]{url}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\_\do\-}
\definecolor{linkc}{rgb}{0.0,0.36,0.52}
\usepackage[colorlinks=true,linkcolor=linkc,citecolor=linkc,urlcolor=linkc,
  pdftitle={Who Must Be Safe for an Atomic Step? Positives and negatives under proof-checked ledgers, closed-epoch handovers, and cross-authority atomic commit},
  pdfauthor={Ember Arlynx},
  pdfsubject={Release 1 (2026-12-23)}]{hyperref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}
\tikzset{
  >={Stealth[length=1.7mm,width=1.3mm]},
  every picture/.style={line width=0.5pt,font=\footnotesize},
  lbl/.style={font=\scriptsize,inner sep=1pt},
  bx/.style={draw,align=center,inner sep=2.5pt,font=\scriptsize},
  grey/.style={fill=black!18},
  faint/.style={draw=black!45,text=black!55},
}

\titleformat{\section}{\Large\bfseries}{\thesection}{0.8em}{}
\titleformat{\subsection}{\large\bfseries}{\thesubsection}{0.7em}{}
\titlespacing*{\section}{0pt}{2.1ex plus .5ex minus .2ex}{1.0ex}
\titlespacing*{\subsection}{0pt}{1.6ex plus .4ex minus .2ex}{0.7ex}
\setlist{nosep,leftmargin=1.6em}
\newtheoremstyle{result}{0.9ex}{0.6ex}{}{}{\bfseries}{.}{0.5em}{}
\theoremstyle{result}
\newtheorem{res}{Result}
\newtheoremstyle{plainish}{0.8ex}{0.6ex}{\itshape}{}{\bfseries}{.}{0.5em}{}
\theoremstyle{plainish}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\newcommand{\GF}{\mathrm{GF}}
\newcommand{\MB}{\,MB}
\newcommand{\kB}{\,kB}
\newcommand{\B}{\,B}
\newcommand{\para}[1]{\smallskip\noindent\textbf{#1}\quad}
\newcommand{\RR}{\raggedright\arraybackslash}
\newcommand{\sub}{\hangindent=1.8em\hangafter=0 }
\newcommand{\rpart}[1]{\par\smallskip\noindent\emph{#1}\ }
\newcommand{\isa}[1]{{\small\path{#1}}}
\newcommand{\lean}[1]{{\small\path{#1}}}
\newcommand{\st}[1]{\textsc{#1}}
\newcommand{\com}{\mathsf{commit}}
\newcommand{\fail}{\mathsf{fail}}
\newcommand{\ch}{\mathrm{chain}}

\begin{document}

\twocolumn[{%
\begin{center}
{\LARGE\bfseries Who Must Be Safe for an Atomic Step?\par}
\vspace{0.6ex}
{\large Positives and negatives under proof-checked ledgers, closed-epoch handovers, and cross-authority atomic commit\par}
\vspace{1.6ex}
{\large Ember Arlynx\par}
\vspace{0.3ex}
{\small \texttt{ember@ember.software} \quad$\cdot$\quad ORCID 0009-0002-3750-9516\par}
\vspace{0.2ex}
{\small 23 December 2026 \quad$\cdot$\quad \emph{IACR AI Policy: Predominantly AI-generated work}\par}
\vspace{0.2ex}
{\small \href{https://doi.org/10.5281/zenodo.25568659}{\texttt{doi:10.5281/zenodo.25568659}} \quad$\cdot$\quad \href{https://doi.org/10.5281/zenodo.25568658}{\texttt{doi:10.5281/zenodo.25568658}} (all versions)\par}
\end{center}
\vspace{0.6ex}
{\small\noindent\textbf{Abstract.}\quad
When state transitions, user signatures, conservation laws, circuit upgrades, and foreign-chain finality receipts are checked by recursive zero-knowledge proofs, a ledger ceases to require validators for execution validity. What no mathematical proof over a local witness can establish is a negative about the world---that no conflicting history was certified elsewhere, that nothing arrived before a deadline, or that a retired roster signed nothing after handing over---or a promise to hold data or release threshold keys. Subtracting existential proofs leaves a four-operation witness authority (\emph{seal}, \emph{cut and custody}, \emph{lane}, \emph{release}) whose common hot path is single-writer consistent broadcast. We implement its signing layer with position-bound one-time hash votes in a puncturable tree written to durable storage before transmission (Rule~P), converting lost vote records from Byzantine equivocation into crash faults ($n \ge 3f + 2c + 1$), cutting steady-state inbound slot traffic to 44.4\kB{} at $n = 31$ ($42\%$ of MAC-core + ML-DSA), and pairing with sparse per-epoch ML-DSA-65 cut keys aggregated across 100 instances into one 111.6\kB{} transparent lattice proof. Across independent authorities whose validator sets change, we present an arbiter-chain atomic commit protocol with 1-safe-arbiter agreement, a 9-case non-re-executing cross-epoch auditor, and tight $(m, l, s)$ safety--liveness bounds ($l > m/2$, $s \ge 2(m-l)+1$). Finally, we prove that erasing epoch keys before signing a handover closes the epoch whenever $b \le \kappa + q - n - 1$, discharging retired-set safety assumptions and allowing self-convicted arbiters to count for both outcomes (Rule~W) so handover forks never block termination. Single- and multi-epoch accountability, closed epochs, arbiter-chain atomic commit, confirmation necessity, handover-fork blocking without erasure, convicted-arbiter termination, key-addressed dictionaries, and the $(m, l, s)$ trade-off are machine-checked in Isabelle/HOL across three sessions (\isa{Atomic_Commit_Rosters}, \isa{Atomic_Commit_Confirmed}, \isa{Atomic_Commit_Erased}); real-time latency formulas and cryptographic hash/lattice reductions are unmechanized arguments. A Rust implementation of the witness authority, the handover verifier, the commit protocol and the auditor accompanies the proofs; it is tested against the rules and is not verified against the Isabelle model.\par}
\vspace{2.4ex}
}]

\section{Introduction}\label{sec:problem}

Alice holds a deed on an instance $I_1$ with 31 validators. Bo holds a payment on an instance $I_2$ with 100 validators. They want to exchange the two atomically, so that both objects change hands or neither does. Each instance is safe while fewer than a third of its active validators are corrupt, the two validator sets do not communicate with each other, and neither relies on stake. What crosses between instances is a \emph{certificate}: signatures of identified validators on a statement, which anyone can forward and anyone can verify.

Suppose first that Alice and Bo designate a third instance $R$, also with 31 validators, to coordinate the exchange. Each participant locks its object, verifies the lock certificate of the other, and certifies that it confirmed; if both confirmations arrive before a deadline height $d$, $R$ certifies $\com$, and otherwise $\fail$. Now let eleven validators of $R$ be corrupt. They sign $\com$ together with ten honest validators and $\fail$ together with the other ten. Twenty-one signatures form a quorum of $R$: Alice's instance receives $\com$ and transfers the deed to Bo, while Bo's instance receives $\fail$ and returns the payment to him. Both participants obeyed every rule, and Alice lost the deed.

Unlike shards sampled from a single global validator population, independent authorities are founded by different operators for different communities, and the parties to an exchange choose among those that exist. An atomic commit protocol across independent authorities must therefore state precisely whose safety each guarantee depends on, and must provide third-party transferable evidence identifying misbehaving validators whenever an unsafe authority violates agreement.

\para{Why proofs do not eliminate witness authorities.} In a conventional blockchain, validators re-execute every program, check every user signature, order concurrent writers, bridge foreign state through committee attestations, and carry multi-kilobyte post-quantum signatures on every vote. Under a recursive zero-knowledge virtual machine, those tasks split cleanly along a logical boundary. An accepted validity proof is an \emph{existential} statement: there exists a valid execution from a committed pre-state root to a committed post-state root. Because existential statements compose by recursion and need nobody's word once verified, execution validity, user signatures, asset conservation, rule upgrades, and foreign-chain finality receipts move out of the consensus layer altogether.

What remains for counted validator sets is everything that is \emph{not} an existential statement over public data: \emph{negatives} about the rest of the world---that no conflicting digest was admitted for the same sequence tag, that nothing arrived before a deadline, or that no conflicting outcome was certified in a cross-authority exchange---together with \emph{promises and secrets} such as serving committed bytes or releasing threshold decryption shares~\cite{arlynx2026when,arlynx2026silent} (unlinking sender network metadata from a batch requires threshold secret-shared shuffling, treated in a companion paper~\cite{arlynx2026shuffle}). Negatives require quorum intersection over every counted member of a chosen roster: a sub-sampled committee can attest presences, but it cannot certify an absence.

\para{Problem statement.} A transaction involves \emph{participants} $I_1, \dots, I_k$, each holding one object, and \emph{arbiters} $R_1, \dots, R_m$, which decide its \emph{outcome}, $\com$ or $\fail$. We require five properties:
\begin{itemize}
\item \emph{Agreement.} No two safe participants apply different outcomes, and none applies two.
\item \emph{Validity.} A safe participant applies $\com$ only if every participant has certified that it locked its object.
\item \emph{Termination.} Every live safe participant that has locked applies an outcome after the deadline, even if other participants have crashed, are unsafe, or fork across a validator-set handover.
\item \emph{Non-triviality.} If all instances are safe and live, all participants lock and confirm, and the confirmations reach $R_1$ in time, the outcome is $\com$.
\item \emph{Accountability.} Any disagreement between correct participants yields signatures identifying $> f$ corrupt validators of an unsafe instance, and never an honest validator.
\end{itemize}

\para{Contributions.} Following this boundary from a single proof-checked ledger out to cross-authority atomic commit resolves three coupled problems, with every formal claim classified strictly in Section~\ref{sec:proved} and Appendix~\ref{app:full} as \textbf{machine-checked in Isabelle/HOL} or an \textbf{unmechanized argument}:
\begin{enumerate}[label=\arabic*.,leftmargin=1.8em]
\item \emph{Positives vs.\ negatives, durable-puncture votes, and sparse cuts (Sections~\ref{sec:semvm}--\ref{sec:say}).} Subtracting existential SemVM proofs (\lean{TurnSys} total-step folds, \lean{.zolean} kernel-verified \lean{VaultFloor} upgrades, and lifted sBPF/EVM programs) leaves a four-operation witness authority (\emph{seal}, \emph{cut and custody}, \emph{lane}, \emph{release}) whose common hot path is single-writer consistent broadcast (\textsc{Ratify}). Binding each vote position to a WOTS+C leaf in a puncturable GGM tree written to durable storage \emph{before} signing (Rule~P) unifies signing capability with the vote record---converting lost signing state from Byzantine equivocation into a crash fault ($n \ge 3f + 2c + 1$), cutting steady-state inbound traffic to 44.4\kB/slot at $n = 31$ ($42\%$ of MAC-core + ML-DSA), and pairing with sparse per-epoch ML-DSA-65 \textsc{Cut} keys aggregated across 100 instances into one 111.6\kB{} transparent Dovetail proof~\cite{centelles2026dovetail}.
\item \emph{Arbiter-chain atomic commit, $(m, l, s)$ trade-off, and non-re-executing accountability (Sections~\ref{sec:chain}--\ref{sec:across}).} Chaining $m$ arbiters sequentially achieves agreement whenever $s = 1$ arbiter is safe, at the inherent unilateral liveness requirement that $l = m$ arbiters answer. We prove and mechanize that $l > m/2$ and $s \ge 2(m - l) + 1$ holds for \emph{every} deterministic certificate-passing commit protocol (\isa{theorem_11_tradeoff}) and is tight (\isa{theorem_12_every_point}); derive the sequential light-client rules (V1)--(V2) for shared multi-transaction handover tables; prove confirmation-step necessity (\isa{unaware_no_commit}); and give a 9-case cross-epoch auditor (\isa{lemma_24}) over key-addressed authenticated tries (\isa{dictionary_is_a_function}) that convicts $\ge f + 1$ members of one validator set across disjoint rosters without re-executing a single block.
\item \emph{Closed epochs and Rule~W elimination of handover-fork lockups (Section~\ref{sec:roster}).} When retired validator sets can be corrupted late, an unsafe arbiter that forks at a handover permanently blocks locked participants in \emph{every} 1-safe-arbiter commit protocol (\isa{fork_blocks}). We prove and mechanize (\isa{closed_epoch}, \isa{erasing_safe}) that erasing epoch keys under Rule~P before releasing a handover signature leaves at most $n - (q - b) \le \kappa - 1$ keys in existence whenever $b \le \kappa + q - n - 1$, discharging retired-set safety (S2) unconditionally from active safety (S1). Because any transferable conviction then proves active-epoch corruption, treating a convicted arbiter as a wildcard certifying both outcomes (Rule~W) preserves 1-safe-arbiter agreement (\isa{agreement_with_convictions}) while guaranteeing termination whenever every arbiter either answers or is convicted (\isa{termination_with_convictions}).
\end{enumerate}

\section{Cells, heads, and witness authorities under a general proving machine}\label{sec:semvm}

Before specifying consensus votes or cross-authority commit rules, we derive what a base layer still has to do once arbitrary state-machine execution is accompanied by a succinct validity proof.

\subsection{Three kinds of statement, books, and theorem-carrying keys}

Everything users require of a distributed ledger falls into one of three logical categories, and a zero-knowledge proof covers only the first:
\begin{itemize}
\item \emph{Positives (existentials).} ``This state transition is valid''; ``these user signatures verify''; ``this batch consumed every request in that signed cut''; ``this new circuit satisfies the account's safety and liveness floor''; ``this sequence of foreign-chain blocks ends in a valid native finality certificate.'' Each statement has the form $\exists w.\; R(x, w)$ and can be checked inside a recursive proof. Once verified, nobody's word is needed and no committee adds safety.
\item \emph{Negatives (universals over the world).} ``No conflicting successor of this state was shown to another reader''; ``nothing was admitted for this tag before deadline $d$''; ``this retired roster signed nothing off its closing chain.'' No mathematical proof over a local witness can establish a negative about what the rest of the world did. A negative can only be attested by the counted roster of witnesses who \emph{would have had to participate} in the positive it denies, via quorum intersection.
\item \emph{Promises and secrets.} ``We will serve the bytes committed by this digest''; ``we will release decryption shares once this digest is ratified and not before''; ``we destroyed our retired epoch keys.'' Proofs can verify well-formedness and make broken promises leave evidence, but cannot substitute for chosen holders.
\end{itemize}

\para{Books, straight-line regions, and total-step turns.} In the SemVM proving architecture, a ledger's transition rule is a \emph{book}: a static collection of straight-line 64-bit word circuits (\emph{regions}) compiled in Lean with a machine-checked refinement theorem (\lean{compile_refines}, \lean{book_sound}), linked through typed call, immutable-arena, sponge-hash, and $\GF(2^{320})$ ports under strictly descending call fuel. Whereas an in-circuit CPU interpreter evaluates every possible instruction mux on every row (788 committed words per sBPF instruction, under $5\%$ arithmetic), lifted straight-line regions eliminate instruction decoding at compile time: 0.34 committed words per lifted sBPF instruction across $99.49\%$ of a 7.2M-instruction slot (\lean{bpfExecute_of_liftPlan}), alongside symbolic basic-block segment templates for deployed EVM bytecode (\lean{SymSound.lift_cont}, \lean{SegSound}).

A ledger state machine is modeled as a \emph{total-step turn system} (\lean{TurnSys}): a state commitment relation paired with a total step in which an invalid or refused input leaves the committed state unchanged and records the reason in public output. An accepted hiding state turn ($\sim$101--105\kB{}, proved in 32\,ms and verified in $\sim$7\,ms; 274--380\kB{} and 7--12\,ms verification for a batch of 21--100 ledger actions) proves that \emph{some} pre-state opens the pre-state root and \emph{every} state opening that root maps under the book's total step to the settled post-state root (\lean{turns_sound}), up to an exhibited hash collision. Fixed-point recursion folds chains of turns and nested child ledgers into a constant-arity 15-word public statement (\lean{fractal_settlement_sound}) without re-executing child programs, enforcing asset conservation across arbitrary nesting depths (\lean{fractal_conservation_all_depths}).

\para{Theorem-carrying keys and foreign chains as books.} A raw circuit verifier key names a circuit without stating what invariant it preserves. Guarding an account or cell by a \emph{floor} (\lean{VaultFloor}) pairs a safety relation (\lean{VaultSafe}) with a progress relation (\lean{VaultLive}). Compiling Lean's own typing kernel into a 24-region SemVM book (\lean{zkLeanSemBook}, checking a 25,085-fact kernel derivation in a 1.06\MB{} \lean{.zolean} certificate verified in 29\,ms) lets an account upgrade its verifier key without issuer or committee trust upon presenting a proof that the new circuit satisfies the floor (\lean{next_size_upgrade_sound}). Foreign chains enter symmetrically: a chain of foreign slots carrying one native finality certificate at its tip is verified inside a book under that foreign chain's own stated fault premise, eliminating separate bridge committees.

\subsection{Cells, heads, and the single-writer hot path}

Subtracting all existentially proved checks leaves a self-contained unit we call a \emph{cell}: a book, a committed state root, and a policy naming the \emph{witness authority} that seals it. A cell's \emph{head} consists of its root, one recursive proof from a prior root, and a witness receipt. Across all cells, a witness authority performs only four operations:
\begin{enumerate}[label=\arabic*.,leftmargin=1.8em]
\item \emph{Seal:} admit at most one digest $D$ per \texttt{(cell, sequence)} tag;
\item \emph{Cut and custody:} sign a forced-inclusion request cut at height $h$ and, where contracted, serve the committed bytes;
\item \emph{Lane:} certify failure or absence once a local height deadline $d$ passes without admission;
\item \emph{Release:} publish a threshold key share gated on the witness's own ratified admission~\cite{arlynx2026when,arlynx2026silent}.
\end{enumerate}

Because a book's transition step is total, a cell's state is a deterministic function of its sequence of sealed inputs: a shared cell seals input-batch digests (allowing sealed orders to fix before decryption), while a private cell seals 72--96\B{} step records without exposing state. In neither case does a reader's safety depend on witnesses checking proofs. Crucially, from below, a cell with a designated proposer/prover seat is a \emph{single-writer object}. Certifying at most one digest per \texttt{(cell, k)} tag from a single writer requires only \emph{consistent broadcast}---one signed \textsc{Ratify} message per validator and height, sharing a single signature across every cell the authority seals at that height---with no leader election, view change, or VM execution on the hot path. If a faulty writer shows conflicting digests to different witnesses, neither reaches a quorum and sequence $k$ wedges without ever certifying two histories. Full multi-round BFT consensus is invoked solely on three exception paths: replacing a silent or wedged writer, deciding a deadline (\emph{lane}), and coordinating an atomic step across root cells that share no parent (Section~\ref{sec:chain}).

\para{Forced-inclusion cuts and port floors.} ``My request was censored by the writer'' is a negative statement and has no validity proof. Forced inclusion converts it into a positive: a user seals a request directly in a witness-signed \emph{cut} at height $h$, and the cell's book takes the cut as a public input whose turn contract requires every request in the cut to be consumed (or explicitly refused by the total step); a writer that skips a cut request has no valid turn proof. Conversely, because concentrating validity into a proof system creates a single point of soundness risk, each parent port enforces a rate-limited \emph{port floor} (\lean{VaultFloor}) in the parent's book and witness clock, bounding the maximum value extractable per interval even if a child proof system breaks, while high-value keys may require conjunctions of independent proof systems. Three distinct instruments govern the stack: \emph{proof in place of trust for what happened; evidence in place of stake for what was signed; choice in place of both for what is held.}

\section{Finality certificates, durable-puncture votes, and sparse cuts}\label{sec:say}\label{sec:erasure}

Since only certificates cross between independent authorities, we now fix what a finality certificate contains, how one-time position-bound votes make hot-path signing crash-safe and compact, and how cross-instance cuts aggregate without distributed key generation.

\subsection{Instances, finality messages, and single-epoch accountability}

An \emph{instance} $X$ orders blocks across epochs. In each epoch $e$ it has a \emph{validator set}: a list of $n$ distinct validators with public keys, quorum size $q$, and target Byzantine tolerance $f$ (in our running example, $(n, q, f) = (31, 21, 10)$ for Alice's cell $I_1$ and arbiter $R$, and $(100, 67, 33)$ for Bo's cell $I_2$). A digest $D$ commits to the chain of blocks $\ch(D)$ from genesis, its length (height), all emitted statements, and the resulting state. After deciding the block at height $h$, an honest validator signs one finality message (\textsc{Ratify}) $\langle X, e, h, H, D \rangle$, where $H$ is the previous epoch's boundary digest (Section~\ref{sec:roster}), obeying two rules:
\begin{enumerate}[label=(F\arabic*),leftmargin=2.4em]
\item It signs $D$ only after verifying that the blocks of epoch $e$ in $\ch(D)$ are valid from the state committed by $H$, and $D$ commits to the resulting state.
\item It signs $D$ only if $D$ extends the last digest it signed in epoch $e$, with the same $H$, after making the signing state update durable before sending the signature.
\end{enumerate}

A set of $\kappa$ finality messages on the same $(X, e, h, H, D)$ from distinct members of epoch $e$'s roster is a \emph{finality certificate} at threshold $\kappa$. A \emph{receipt} pairs a statement with its Merkle path into $\ch(D)$ and a certificate for $D$. A separate post-decision ratifier~\cite{civit2025abcpp,kokoriskogias2026orcaella} is essential: in multi-round BFT protocols such as Tendermint, honest validators may precommit different blocks across views of one height~\cite{buchman2018latest}, so conflicting precommit quorums alone do not distinguish honest view changes from Byzantine equivocation~\cite{taheri2026sok}.

Two threshold-$\kappa$ certificates share at least $2\kappa - n$ signers. When $b \le 2\kappa - n - 1$ members are corrupt, at least one common signer is honest, so by (F2) one digest extends the other and \emph{all certified statements lie on one valid chain}. Two statements are \emph{incompatible} if no valid block sequence from any initial state contains both. If one validator set certifies two incompatible statements (or conflicting digests), all $\ge 2\kappa - n$ common signers violated (F1)--(F2); both safety under $f$ faults and third-party conviction of $\ge f + 1$ faulty signers require
\begin{equation}\label{eq:sound}
  2\kappa - n \;\ge\; f + 1
\end{equation}
(Result~\ref{res:one}; certificates of only $f + 1$ signers~\cite{herlihy2019deals} can be disjoint when an instance is unsafe). Under partial synchrony~\cite{dwork1988consensus}, an instance is \emph{live} if after stabilization it certifies every valid request within time $C$, its height grows, and its receipts can be fetched by an unprivileged \emph{relayer} (delay $\delta$).

\subsection{Position-bound WOTS+C votes and Rule P}

In classical post-decision signing, a validator holds a long-lived secret key beside a separate log of what it signed; if a disk failure loses that log while the key survives, an honest restart can sign a conflicting digest and be convicted alongside Byzantine peers. Unifying the signing key with the durable vote record eliminates this hazard.

In \isa{crates/pqtr-sched}, each validator holds one 32-byte master seed per epoch at the root of a binary Goldreich--Goldwasser--Micali (GGM) puncturable tree ($\sim$12.9\kB{} frontier state after 1,000 punctures). Each leaf corresponds to a tuple \texttt{(epoch, height, view, kind)}:
\begin{itemize}
\item \emph{Digest-naming votes} (\textsc{Propose}, \textsc{Notarize}, \textsc{Ratify}) derive a fixed-sum Winternitz one-time signing key (WOTS+C~\cite{hulsing2022sphincsc}: 608\B{} signature and 3,060 hash steps at $w = 256$, or 968\B{} and 604 steps / 1,184\B{} and 360 steps at $w \in \{32, 16\}$), whose public key folds into the validator's 32-byte Merkle vote root. Two distinct signatures under one leaf form a self-verifying 1.7\kB{} conviction (`03-ots-votes.out` verifies that one signature admits zero other signable digests, while a double vote exposes only that single leaf in $\sim 2^{39}$ salt trials without affecting independent leaves).
\item \emph{Position-only votes} (\textsc{Finalize}, \textsc{Skip}) carry no digest and simply reveal a 32-byte leaf preimage checked against the Merkle root in 4.3--4.6\,$\mu$s.
\item \emph{Per-epoch \textsc{Cut} key:} instances participating in cross-instance aggregation generate one per-epoch ML-DSA-65~\cite{nist2024fips204} key (1,952\B{} public key) committed in the epoch handover and used solely for sparse \textsc{Cut} checkpoints and boundary digests.
\end{itemize}

\para{Rule P (puncture before send).} Honest validators enforce three durable-ordering clauses:
\begin{enumerate}[label=(P\arabic*),leftmargin=2.4em]
\item Derive leaf $p$ in volatile memory, puncture $p$ in the GGM frontier and flush the punctured master to durable storage, then sign/send and zeroize the volatile leaf.
\item Upon deciding height $h$, puncture all remaining unused positions of height $h$.
\item Before emitting \textsc{Ratify} or \textsc{Cut} on the epoch's boundary digest $H_e$ (or upon observing a valid handover certificate for epoch $e$), durably puncture the entire epoch-$e$ GGM tree and erase the epoch-$e$ \textsc{Cut} secret key.
\end{enumerate}

Verified across every crash point between derivation, persistence, and transmission in \isa{crates/pqtr-sched/tests/votes.rs}, a crash after durable puncture drops at most one vote and never re-signs on restart, while losing the key file silences the validator for the rest of the epoch---converting a lost record from Byzantine equivocation into a crash fault. Because transferable votes allow any member to forward a quorum certificate without relying on $f + 1$ MAC senders staying online~\cite{alpenglow2026,kniep2026dqs}, the roster tolerates $f$ Byzantine and $c$ crashed members whenever
\begin{equation}\label{eq:crashroster}
  n \;\ge\; 3f + 2c + 1, \qquad q \;=\; n - f - c,
\end{equation}
so $2q - n = n - 2f - 2c \ge f + 1$. At $n = 31$, this admits $(f, c, q) \in \{(10, 0, 21),\, (8, 3, 20),\, (6, 6, 19),\, (4, 9, 18)\}$ (vs.\ $n \in \{31, 34, 37, 40\}$ if crashes count as Byzantine), cuts good-case inbound slot bandwidth by $2.39\times$ (Table~\ref{tab:votebudget}), and exposes $m = 2q - n$ culprits on any hot-path fork (raising Orcaella prefix-recovery resilience~\cite{kokoriskogias2026orcaella} at $n = 100, (f, c) = (20, 19), k = 75$ from $b \le 15$ under a MAC core to $b \le 26$).

\begin{table}[t]
\centering\footnotesize
\setlength{\tabcolsep}{1.7pt}
\caption{Steady-state inbound witness bandwidth per slot ({\small\texttt{03-layer-budget.out}}) and 100-instance \textsc{Cut} certificate sizes ($n = 31, q = 21$; Dovetail row measured~\cite{centelles2026dovetail}).}\label{tab:votebudget}
\begin{tabular}{@{}lrrr@{}}
\toprule
Metric & $n{=}31$ & $n{=}100$ & $n{=}1{,}000$ \\
\midrule
MAC + ML-DSA \textsc{Ratify} & 106.1\kB & 349.8\kB & 3,529.5\kB \\
WOTS+C + \textsc{Ratify} & \textbf{44.4\kB} & \textbf{146.5\kB} & \textbf{1,478.5\kB} \\
Keys (hash / +\textsc{Cut}) & 1.0/61.5\kB & 3.2/198\kB & 32/1,984\kB \\
1-cell cert (hash/ML-DSA) & 24.9/69.5\kB & 79.3/222\kB & 790/2,207\kB \\
\midrule
\multicolumn{4}{@{}l@{}}{\emph{100-instance cut ($2{,}100$ signers at $n = 31, q = 21$):}} \\
\quad ML-DSA-65 / WOTS+C lists & \multicolumn{3}{r@{}}{6.95\MB{} / 2.49\MB} \\
\quad Dovetail proof (0.96\,s, meas.) & \multicolumn{3}{r@{}}{\textbf{111.6\kB} ($62.3\times$ smaller)} \\
\bottomrule
\end{tabular}
\end{table}

\para{Sparse Dovetail \textsc{Cut} aggregation and the token-buffer lower bound.} A certificate travels in one of three policy-selected forms: \emph{held} locally by members (0\B), a \emph{list} of $q$ WOTS+C \textsc{Ratify} signatures with paths (24.9\kB{} at $n = 31$, smaller than both ML-DSA lists and lattice proofs up to $n \approx 100$), or an \emph{aggregate} Dovetail Module-SIS/LWE proof~\cite{centelles2026dovetail} compressing $2{,}100$ ML-DSA-65 \textsc{Cut} signatures across 100 instances into \textbf{111.6\kB{}} (111,601\B{}, proved in 0.96\,s, $62.3\times$ smaller than raw ML-DSA lists and $22.3\times$ smaller than hash lists, with raw lists always valid as a liveness fallback). This steps cleanly outside Theorem~13 of Ducros, Loss, and Rambaud~\cite{ducros2026lower}: their $\Omega(n \cdot t)$ lower bound models signatures as incompressible tokens inside opaque per-party buffers where each transmission vouches for at most one new signer, whereas Dovetail takes raw signature bytes as a proof witness under registered public keys with zero distributed key generation (moving linear per-signer work from wire bytes to millisecond verifier dot products). Because ML-DSA-65 is not forward-secure, \textsc{Cut} keys \emph{must} be per-epoch keys erased under (P3) so aggregation never reopens retired epochs.

\section{Cross-authority atomic commit}\label{sec:chain}\label{sec:enough}

When Alice's cell $I_1$ and Bo's cell $I_2$ share a parent ledger, an atomic swap is a single balanced parent turn checking both children's proofs. When $I_1$ and $I_2$ are independent root authorities with no common ancestor, no single proof encompasses their joint uniqueness; they coordinate through finality certificates across designated arbiters $R_1, \dots, R_m$.

\subsection{Transaction descriptors, protocol rules, and forced guards}

The parties sign a \emph{transaction descriptor} $F$ whose hash $T = \mathrm{Hash}(F)$ tags every statement. For each participant $I_j$ ($j \in \{1, \dots, k\}$), $F$ names the object $x_j$, its consumed version $v_j$, a last locking height $a_j$, and the effect of $\com$; it further lists distinct arbiters $R_1, \dots, R_m$ in order, $R_1$'s deadline height $d$, and for every involved instance $X$ a \emph{trusted checkpoint} and an admissible \emph{threshold rule} $\kappa_X(e)$ (Section~\ref{sec:roster}).

\begin{table*}[t]
\caption{Requests of an atomic transaction $T = \mathrm{Hash}(F)$ with descriptor $F$. $\Lambda$ has one $\st{Locked}(T, x_i, v_i)$ receipt per participant; $\Gamma$ has one $\st{Confirmed}(T)$ receipt per participant; $\Theta$ has one self-contained proof of $\st{Confirmed}(T)$ per participant checked from $F$'s checkpoints alone. An outcome certificate $\Phi$ for $(T, o)$ covers $R_1, \dots, R_m$ ($\st{Commit}(T)$ or $\st{Fail}(T)$ at $R_1$, $\st{Endorsed}(T, o)$ at $R_{i \ge 2}$). Under closed epochs and Rule~W (Section~\ref{sec:rulew}), each arbiter slot of $\Psi$ and $\Phi$ also accepts an unsigned receipt accompanied by a self-contained conviction of that arbiter from $F$'s checkpoint. Every guard checks that $F$ is complete and signed by all named owners.}\label{tab:rules}
\centering\small
\begin{tabularx}{\textwidth}{@{}l>{\RR}p{0.21\textwidth}>{\RR}X>{\RR}p{0.25\textwidth}@{}}
\toprule
At & Request & Guard & Effect and statement \\
\midrule
$I_j$ & $\st{Lock}(F)$ &
  owner of $x_j$ signed $F$; $x_j$ free at version $v_j$; height $< a_j$ &
  $x_j$ locked for $T$; $\st{Locked}(T, x_j, v_j)$ \\
$I_j$ & $\st{Confirm}(F, \Lambda)$ &
  $x_j$ locked for $T$ at version $v_j$; $\Lambda$ valid &
  lock marked confirmed; $\st{Confirmed}(T)$ \\
$I_j$ & $\st{Apply}(F, o, \Phi)$ &
  $\Phi$ valid outcome certificate for $(T, o)$; $x_j$ locked for $T$ at $v_j$; if $o = \com$, lock is confirmed &
  effect of $o$; $x_j$ free at version $v_j + 1$; $\st{Applied}(T, o)$ \\
$I_j$ & $\st{Apply}(F, \fail, \Phi)$ &
  $\Phi$ valid for $(T, \fail)$; owner signed $F$; $x_j$ free at $v_j$; height $< a_j$ &
  $x_j$ free at version $v_j + 1$; $\st{Applied}(T, \fail)$ \\
$R_1$ & $\st{Commit}(F, \Gamma)$ &
  $\Gamma$ valid; $\com$ not recorded for $T$; height $< d$ &
  $\com$ recorded for $T$; $\st{Commit}(T)$ \\
$R_1$ & $\st{Fail}(F)$ &
  $\com$ not recorded for $T$; height $\ge d$ &
  $\st{Fail}(T)$ \\
$R_i$, $i \ge 2$ & $\st{Endorse}(F, o, \Psi, \Theta)$ &
  $\Psi$ has receipt for $o$ from $R_1, \dots, R_{i-1}$; if $o = \com$, $\Theta$ valid from $F$; nothing recorded for $T$ &
  $o$ recorded for $T$; $\st{Endorsed}(T, o)$ \\
\bottomrule
\end{tabularx}
\end{table*}

\begin{figure*}[t]
\centering
\resizebox{\textwidth}{!}{
\begin{tikzpicture}[x=1cm,y=1cm]
\tikzset{req/.style={draw,fill=white,align=center,inner sep=2.5pt,font=\scriptsize,minimum height=7.5mm},
  note/.style={lbl,fill=white,align=center,inner sep=1pt}}
\foreach \y/\t in {0/{$I_1$ (deed)},-1.4/{$R_1$},-2.8/{$R_2$},-4.2/{$I_2$ (payment)}} {
  \node[anchor=west,font=\footnotesize] at (0,\y) {\t};
  \draw[black!40] (1.95,\y) -- (17.3,\y);}
\foreach \y in {0,-4.2} \fill[black!30] (3.4,\y-0.07) rectangle (16.0,\y+0.07);
\foreach \y in {0,-4.2} \node[lbl,fill=white] at (10.9,\y) {locked for $T$, no timeout};
\node[req] (l1) at (3.0,0) {$\st{Lock}(F)$\\[1pt]$\st{Locked}(T,x_1,v_1)$};
\node[req] (l2) at (3.0,-4.2) {$\st{Lock}(F)$\\[1pt]$\st{Locked}(T,x_2,v_2)$};
\node[req] (k1) at (6.3,0) {$\st{Confirm}(F,\Lambda)$\\[1pt]$\st{Confirmed}(T)$};
\node[req] (k2) at (6.3,-4.2) {$\st{Confirm}(F,\Lambda)$\\[1pt]$\st{Confirmed}(T)$};
\node[req] (c) at (9.55,-1.4) {$\st{Commit}(F,\Gamma)$,\\height below $d$\\[1pt]$\st{Commit}(T)$};
\node[req] (e) at (12.8,-2.8) {$\st{Endorse}(F,\com,\Psi)$\\[1pt]$\st{Endorsed}(T,\com)$};
\node[req] (a1) at (16.1,0) {$\st{Apply}(F,\com,\Phi)$\\[1pt]$\st{Applied}(T,\com)$};
\node[req] (a2) at (16.1,-4.2) {$\st{Apply}(F,\com,\Phi)$\\[1pt]$\st{Applied}(T,\com)$};
\draw[->] (l1.south east) -- (k2.north west);
\draw[->] (l2.north east) -- (k1.south west);
\node[note] at (3.45,-2.1) {$\Lambda$: both\\lock receipts};
\draw[->] (k1.south east) -- (c.west);
\draw[->] (k2.north east) -- (c.south west);
\node[note] at (7.0,-2.1) {$\Gamma$: both\\confirmations};
\draw[->] (c.south east) -- (e.west);
\node[note] at (10.35,-2.6) {$\Psi$: receipt of $R_1$};
\draw[->] (e.north east) -- (a1.south west);
\draw[->] (e.south east) -- (a2.north west);
\node[note] at (15.9,-2.1) {$\Phi$: receipts of\\$R_1$ and $R_2$};
\foreach \a/\b/\t in {1.95/4.05/C,4.05/5.25/{\delta},5.25/7.35/C,7.35/8.5/{\delta},8.5/10.6/C,10.6/11.7/{\delta},11.7/13.9/C,13.9/15.05/{\delta},15.05/17.15/C}
  {\draw[|<->|,black!65] (\a,-5.0) -- node[lbl,fill=white] {$\t$} (\b,-5.0);}
\end{tikzpicture}}
\caption{Alice ($I_1$, 31 validators) and Bo ($I_2$, 100 validators) exchange across two arbiters $R_1, R_2$. Each box shows the ordered request above its certified statement; grey bars indicate lock duration ($4C + 3\delta$ for $m = 1$, plus $C + \delta$ per additional arbiter).}\label{fig:flow}
\end{figure*}

Table~\ref{tab:rules} and Figure~\ref{fig:flow} specify the protocol. Every guard is forced by an explicit failure execution (Table~\ref{tab:lane}, reproduced exhaustively in Appendix~\ref{app:model}):
\begin{itemize}
\item \emph{A single deadline, at $R_1$ only.} If $R_1$ and $R_2$ decided independently against local deadlines, network skew around the deadline would make $R_1$ certify $\com$ and $R_2$ certify $\fail$ with both safe and no outcome certificate ever forming (run I1), while 2-of-3 independent decisions either deadlock under one crash (I2) or disagree under one unsafe arbiter (I3; cf.~\cite{kupcu2009multiple}). Later arbiters therefore do not decide against deadlines: each attests once that all predecessors certified $o$.
\item \emph{Locks without local timeouts.} If Bo's instance released a lock after a local timeout while an outcome certificate was delayed in transit, Alice could apply $\com$ and Bo $\fail$ with all instances safe and \emph{zero} incompatible statements signed anywhere (run L1; Proposition~\ref{prop:timeout}).
\item \emph{End-to-end and pre-decision verification.} Accepting only $R_m$'s receipt lets $R_m$ alone break agreement (run C1); trusting arbiters for locks lets one unsafe arbiter commit without locks (V1, M4). Crucially, participants must verify all peer locks and emit $\st{Confirmed}(T)$ \emph{before} $R_1$ decides: if peer locks were checked only at $\st{Apply}$, an unsafe $I_1$ could show $R_1$ a lock chain and show $I_2$ a conflicting handover chain without the lock, leaving $I_2$ permanently locked after $R_1$ committed (run M1). Later arbiters $R_{i \ge 2}$ verify $\Theta$ as \emph{self-contained proofs} from $F$'s checkpoints alone rather than against their local handover tables, preventing an unsafe $R_1$ from committing without confirmations (M12) while avoiding handover-split deadlocks (M3).
\item \emph{Object versions, permanent commit records, and descriptor expiry.} Consumed versions $v_j$ and dummy-counter locks for output-only participants prevent cross-session replay (runs Y1, Y3)~\cite{sonnino2019replay}. $R_1$ retains its set of committed transactions permanently and answers past deadlines so post-deadline $\st{Fail}$ requests neither frame honest signers (P1, P2; Proposition~\ref{prop:prune}) nor strand late locks (Q1, Q2; Proposition~\ref{prop:old}). Before $a_j$, owner-signed $\fail$ on a free object cancels abandoned descriptors cleanly without letting third parties or stale counterparties cancel newer operations (F1, F2).
\end{itemize}

\begin{table}[t]
\caption{Protocol rules and the violation caused by omitting each (model runs in Appendix~\ref{app:model}).}\label{tab:lane}
\centering\footnotesize
\begin{tabularx}{\columnwidth}{@{}>{\RR}X>{\RR}p{0.41\columnwidth}l@{}}
\toprule
Rule omitted & Violation & Run \\
\midrule
only $R_1$ has a deadline & no outcome certificate exists & I1 \\
\sub 2-of-3 suffice (1 crash / 1 unsafe) & deadlock / disagreement & I2, I3 \\
locks have no local timeout & disagreement, zero evidence & L1 \\
verify every arbiter's receipt & $R_m$ alone breaks agreement & C1 \\
verify locks before $R_1$ decides & unsafe arbiter breaks V (V1) or peer fork blocks forever (M1) & V1, M1 \\
$R_{i \ge 2}$ checks $\Theta$ self-contained & unsafe $R_1$ or peer blocks forever & M12, M3 \\
versions $v_j$; output cells lock & replay / duplicate creation & Y1, Y3 \\
$R_1$ keeps record \& always answers & honest signers blamed / lockup & P1, Q1 \\
free-object $\fail$ checks owner \& $a_j$ & 3rd party or old $F$ cancels op & F1, F2 \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Single-epoch safety, participants as arbiters, and containment}

For fixed validator sets (extended across handovers in Section~\ref{sec:roster}), if at least one arbiter $R_i$ is safe, all statements $R_i$ certifies lie on one valid chain containing at most one outcome for $T$ ($R_1$ commits only below $d$, fails only from $d$ on when $\com$ is absent, and $R_{i \ge 2}$ endorses once). Because every applying participant verifies $R_i$'s receipt and advances $x_j$ past $v_j$, agreement holds whenever \emph{one} arbiter is safe (Result~\ref{res:agree}). In particular, if at most one participant is not also designated as an arbiter under the same checkpoint and rule, agreement holds among safe participants with \emph{zero} external trust (Corollary~\ref{cor:own}). Validity holds unconditionally without trusting any arbiter because $\com$ requires a confirmed lock (Result~\ref{res:valid}); losses are contained strictly to $x_j$ (Result~\ref{res:loss}); and any disagreement stores both outcome certificates on chain, convicting $\ge 2\kappa - n \ge f + 1$ validators at every arbiter.

\section{A lower bound on liveness}\label{sec:price}

Chaining $m$ arbiters requires only $s = 1$ safe arbiter for agreement, while requiring all $l = m$ arbiters to answer for unilateral termination (Theorem~\ref{thm:answer}). Adding an arbiter weakens the safety assumption and strengthens the liveness assumption. An indistinguishability partitioning argument proves that this trade-off is inherent to atomic commit.

\para{Why each tolerated crash costs two safe arbiters.} Suppose $m$ external arbiters are given, agreement holds whenever $s$ are safe, and a locked participant terminates unilaterally whenever $l$ are live. Partition the participants into two groups served by $l$-arbiter sets $L_1, L_2$ covering all $m$ arbiters. If $l \le m/2$, $L_1$ and $L_2$ can be disjoint; if $l > m/2$, they overlap in $|Q| = 2l - m$ arbiters while $2(m - l)$ arbiters sit outside $Q$. Walking the prefixes of a fault-free committing execution $E_0, \dots, E_N$, isolated continuations of Group~1 and Group~2 must transition from $\fail$ ($E_0$, where peers have not locked) to $\com$ ($E_N$) at the \emph{same} critical event $z_{j+1}$, which must therefore occur at an overlap arbiter $Y \in Q$. If all $2l - m$ overlap arbiters in $Q$ are unsafe and equivocate---showing Group~2 the state after $z_{j+1}$ ($\com$) and Group~1 the state before $z_{j+1}$ ($\fail$)---while all $2(m - l)$ outside arbiters remain safe, agreement fails unless $s > 2(m - l)$:
\begin{equation}\label{eq:price}
  l \;>\; \frac{m}{2}, \qquad s \;\ge\; 2(m - l) + 1
\end{equation}
(Figure~\ref{fig:tradeoff}; Result~\ref{res:price}, \isa{theorem_11_tradeoff}). Conversely, running PBFT views~\cite{castro1999practical} among the $m$ arbiters with quorum $l$, view-entry threshold $m - l + 1$, view timer $w\tau > 4\beta$, and $\Lambda$ justifying $\com$ attains every triple $(m, l, s)$ allowed by~\eqref{eq:price} (\isa{theorem_12_every_point}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.05cm,y=0.72cm]
\fill[black!13] (2.75,5.35) -- (2.75,5.2) -- (4.85,1) -- (4.85,0.7) -- (5.35,0.7) -- (5.35,5.35) -- cycle;
\draw (3,5) -- (5,1);
\draw[->] (0.4,0.4) -- (5.9,0.4);
\node[lbl] at (3.1,-0.4) {$l$: live arbiters sufficient for termination};
\draw[->] (0.4,0.4) -- (0.4,5.9);
\node[lbl,rotate=90] at (-0.25,3) {$s$: safe arbiters required for agreement};
\foreach \i in {1,...,5} {\node[lbl,anchor=north] at (\i,0.3) {\i};\node[lbl,anchor=east] at (0.3,\i) {\i};}
\draw[densely dashed] (2.5,0.4) -- (2.5,5.7);
\node[lbl,anchor=south] at (2.5,5.7) {$l=m/2$};
\foreach \l in {1,...,5} \foreach \s in {1,...,5} {
  \pgfmathtruncatemacro\ok{(2*\l>5)&&(\s>=2*(5-\l)+1)}
  \pgfmathtruncatemacro\tight{(2*\l>5)&&(\s==2*(5-\l)+1)}
  \ifnum\ok=1 \ifnum\tight=1 \node[circle,fill,inner sep=2.1pt] at (\l,\s) {}; \else \node[circle,fill,inner sep=1.1pt] at (\l,\s) {}; \fi
  \else \node[circle,draw=black!60,fill=white,inner sep=1.2pt] at (\l,\s) {}; \fi}
\node[lbl,anchor=west] at (5.4,1) {Section~\ref{sec:chain}};
\end{tikzpicture}
\caption{Achievable $(l, s)$ pairs for $m = 5$ arbiters under~\eqref{eq:price}. Filled circles are attained ({\small\texttt{theorem\_12\_every\_point}}); open circles are impossible ({\small\texttt{theorem\_11\_tradeoff}}). Section~\ref{sec:chain} operates at $(l, s) = (m, 1)$.}\label{fig:tradeoff}
\end{figure}

\begin{table}[t]
\caption{Arbiter configurations for $k$ participants. Under closed epochs and Rule~W (Section~\ref{sec:rulew}), handover forks convict and cease to block; only silent crashed arbiters block unilateral termination.}\label{tab:arbiters}
\centering\footnotesize
\begin{tabularx}{\columnwidth}{@{}>{\RR}p{0.27\columnwidth}>{\RR}X>{\RR}X@{}}
\toprule
Arbiters & Safe participants disagree only if & Unilateral termination blocks if \\
\midrule
1 external instance & it is unsafe & it does not answer \\
$m$ chained external & all $m$ arbiters are unsafe & any arbiter is silent (or forks without Rule~W) \\
panel ($m, l, s = 2(m{-}l){+}1$) & $\ge m - s + 1$ arbiters unsafe & $\ge m - l + 1$ arbiters silent \\
all $k$ participants & never & any participant does not answer \\
\bottomrule
\end{tabularx}
\end{table}

Inequality~\eqref{eq:price} extends Lamport's consensus bound~\cite{lamport2002lower,clement2009upright,malkhi2019flexible,tas2024circuit} to atomic commit where participants lock and act independently. Table~\ref{tab:arbiters} contrasts the operating points: interior view-protocol points ($l < m$) suit a collectively trusted panel ($m = 4, l = 3 \implies s = 3$), whereas for two strangers who each name one arbiter they trust ($m = 2$, ``I trust mine, you trust yours''),~\eqref{eq:price} admits \emph{only} $(l, s) = (2, 1)$---the arbiter chain. When participants agree to depend on one another's liveness after an arbiter crash, cooperative termination (\textsc{Freeze}/\textsc{Exit}, Appendix~\ref{app:exit}) releases locks even if all arbiters crash.

\section{Validator-set changes, closed epochs, and convicted arbiters}\label{sec:roster}\label{sec:retired}\label{sec:safefor}\label{sec:rulew}

Because an atomic transaction waits for a deadline and for the slowest arbiter, validator sets can change mid-transaction via an in-chain \emph{handover} naming epoch $e + 1$ and its roster. We first establish sequential verification across handovers without key erasure, and then show how Rule~P closes retired epochs and removes handover-fork lockups via Rule~W.

\subsection{Checkpoints, threshold rules, and sequential verification (V1)--(V2)}

Every clause of multi-epoch verification is forced by an attack requiring at most $f$ (often zero or one) corrupt active validators (Table~\ref{tab:follow}):
\begin{itemize}
\item \emph{Start strictly at $F$'s full checkpoint, including $(n, q, f, H)$.} If Alice's cell started verification from its latest recorded state of $R$ (or matched only epoch numbers), a third party could run a dummy transaction naming a false $R$-checkpoint it controls, record false handovers at Alice's cell, and later forge $\fail$ for Alice's real transaction (runs H10, H11). If consensus states omitted $(n, q, f)$, a third party could submit $R$'s true keys with stated quorum $q = 1$, letting \emph{one} corrupt validator poison shared handover tables (run H18; Proposition~\ref{prop:shortcuts}). A \emph{consensus state} is therefore the full tuple $(e, \text{validators}, n, q, f, H)$, compared for exact equality.
\item \emph{Threshold rules $\kappa(e)$ and counted distinct keys.} Fixing a constant signer count breaks safety when an arbiter grows ($31 \to 100$, where $33 > 21$ corrupt members forge certificates, H13) and breaks liveness when it shrinks ($100 \to 31$, H14). $F$ therefore specifies an admissible \emph{rule} $q(e) \le \kappa(e) \le n(e)$ (e.g., quorum $q(e)$ or fraction~\cite{ibc2026ics}), and verifiers count distinct listed keys themselves rather than trusting a stated $n$ (7 keys with stated $n = 4, q = 3, f = 1$ have disjoint quorums, G8, G9).
\item \emph{Merkle paths into boundary digests $H_e$, and $H_e$ in every finality message.} Once a verifier records handover boundary digest $H_e$, retired epoch-$e$ statements are accepted \emph{only} via Merkle paths into $H_e$ (preventing post-recording retired-set forks while keeping pre-handover decisions live if epoch $e + 1$ crashes, H1, H2, H5). Including $H_e$ in every epoch-$(e+1)$ finality message prevents retired epoch-1 keys from misleading an offline epoch-3 validator via a fake epoch-2 bridge into signing valid keys over a false history (H6, H7).
\end{itemize}

\begin{figure*}[t]
\centering
\resizebox{\textwidth}{!}{
\begin{tikzpicture}[x=1cm,y=1cm]
\tikzset{ent/.style={draw,align=center,inner sep=3pt,font=\scriptsize},
  st/.style={draw,align=left,inner sep=3pt,font=\scriptsize}}
\def\blk#1{\draw (#1,0) rectangle (#1+0.6,-0.5);}
\draw[densely dashed] (0.1,-0.25) -- (0.8,-0.25);
\foreach \x in {0.8,2.0,3.2,4.4,6.0,7.2,8.4,9.6,11.2,12.4,13.6} \blk{\x}
\foreach \x in {1.4,2.6,3.8,5.0,6.6,7.8,9.0,10.2,11.8,13.0} \draw (\x,-0.25) -- ++(0.6,0);
\draw (5.0,-0.25) -- (6.0,-0.25) (10.2,-0.25) -- (11.2,-0.25);
\draw[densely dashed] (14.2,-0.25) -- (15.2,-0.25);
\foreach \x in {0.8,4.4,9.6} \fill[black!30] (\x,0) rectangle (\x+0.6,-0.5);
\foreach \x in {0.8,4.4,9.6} \draw (\x,0) rectangle (\x+0.6,-0.5);
\foreach \x/\t in {1.1/{H_{e-1}},4.7/{H_e},9.9/{H_{e+1}}} \node[font=\scriptsize] at (\x,0.22) {$\t$};
\foreach \a/\b/\t in {1.7/5.0/{epoch $e$},5.3/10.2/{epoch $e+1$},10.5/15.2/{epoch $e+2$}}
  \draw[|<->|,black!65] (\a,-0.8) -- node[lbl,fill=white] {\t} (\b,-0.8);
\node[ent,line width=1pt] (e1) at (3.0,1.6) {epoch $e$, its validator set, $H_{e-1}$\\\textbf{checkpoint in $F$}};
\node[ent] (e2) at (8.0,1.6) {epoch $e+1$, its validator set, $H_e$\\next consensus state};
\node[ent,line width=1pt] (e3) at (13.0,1.6) {epoch $e+2$, its validator set, $H_{e+1}$\\\textbf{latest consensus state}};
\draw[->,line width=0.9pt] (e1) -- (e2); \draw[->,line width=0.9pt] (e2) -- (e3);
\node[lbl,align=center] at (5.5,2.35) {handover at $H_e$, signed by\\$\kappa(e)$ validators of epoch $e$};
\node[lbl,align=center] at (10.5,2.35) {handover at $H_{e+1}$, signed by\\$\kappa(e+1)$ validators of epoch $e+1$};
\draw[->] (4.7,0.42) -- (5.5,1.55); \draw[->] (9.9,0.42) -- (10.5,1.55);
\node[st] (a) at (2.75,-2.0) {\textbf{accepted}: a statement of epoch $e$,\\with a Merkle path to $H_e$};
\node[st] (b) at (13.0,-2.0) {\textbf{accepted}: a statement after $H_{e+1}$,\\signed by $\kappa(e+2)$ validators of epoch $e+2$};
\node[st,densely dashed] (c) at (7.85,-2.0) {\textbf{rejected}: anything else, such as a receipt\\of epoch $e$ for a statement not in $\ch(H_e)$};
\draw[->] (a.north -| 2.3,0) -- (2.3,-0.5);
\draw[->] (b.north -| 11.5,0) -- (11.5,-0.5);
\end{tikzpicture}}
\caption{Sequential verification of instance $X$ across two handovers under (V1)--(V2), starting strictly at $F$'s checkpoint. Grey boundary blocks carry handovers; once $H_e$ is recorded, retired epoch-$e$ signatures off $\ch(H_e)$ are rejected.}\label{fig:walk}
\end{figure*}

Honest validators obey two additional signing rules, and verifiers obey (V1)--(V2) (Figure~\ref{fig:walk}):
\begin{enumerate}[label=(F\arabic*),leftmargin=2.4em,start=3]
\item A handover stands only in the final block of epoch $e$ (no valid epoch-$e$ chain continues past it) and names epoch $e + 1$ and a roster with valid parameters ($q' \le n'$, $2q' - n' \ge f' + 1$).
\item A validator of epoch $e + 1$ starts from boundary digest $H_e$, includes $H_e$ in every finality message, and signs only digests extending $\ch(H_e)$ by at least one block (preventing double-handover framing on $H_e$ itself, run G6).
\end{enumerate}
\begin{enumerate}[label=(V\arabic*),leftmargin=2.4em]
\item A certificate is \emph{valid under} consensus state $(e, V, n, q, f, H)$ and rule $\kappa$ if it has $\ge \kappa(e)$ distinct signers in $V$ for epoch $e$, carries $H$, and properly extends $\ch(H)$. On a valid handover receipt naming valid $(e+1, V', n', q', f')$, the verifier records the first such next consensus state $(e+1, V', n', q', f', H_e)$.
\item Starting strictly at $F$'s checkpoint for $X$, the verifier follows recorded next consensus states under $\kappa_X$ (\emph{verified sequence}) and accepts a statement either on a certificate valid under the latest state (for heights above its boundary digest) or via a Merkle path into an earlier recorded boundary digest $H_e$.
\end{enumerate}

\begin{table}[t]
\caption{Multi-epoch verification clauses (V1)--(V2) and the violation caused by omitting each.}\label{tab:follow}
\centering\footnotesize
\begin{tabularx}{\columnwidth}{@{}>{\RR}X>{\RR}p{0.42\columnwidth}l@{}}
\toprule
Clause omitted & Violation & Run \\
\midrule
start strictly at $F$'s checkpoint & 3rd-party tx poisons handover table & H10, H11 \\
include $(n, q, f)$ in consensus state & 1 corrupt signer per arbiter breaks AG & H18 \\
rule $\kappa(e)$ (not fixed count) & unsafe on growth; stuck on shrink & H13, H14 \\
check $2q-n \ge f+1$ \& count keys & 0-overlap quorums, zero evidence & G8, G9 \\
retire epoch to Merkle paths in $H_e$ & late retired-set fork or crash lockup & H1--2, H5 \\
carry $H$ \& add $\ge 1$ block to $H$ & misled later epoch; honest framing & H6--7, G6 \\
active safety (S1) even if unused & participant applies either outcome & H20 \\
\bottomrule
\end{tabularx}
\end{table}

\para{Safety (S1)--(S2) and two impossibility theorems without key erasure.} Without key erasure, an instance $X$ is \emph{safe for $T$} iff: \textbf{(S1)} every canonical validator set is safe while active and $F$'s checkpoint is canonical, and \textbf{(S2)} whenever a correct instance of $T$ uses a certificate under a canonical consensus state of $X$, that validator set is still safe at that moment (Result~\ref{res:follow}; Proposition~\ref{prop:needed}). Under late corruption of retired sets, two negative theorems hold across \emph{all} protocols in the abstract commit-with-handover model:
\begin{enumerate}[label=\arabic*.,leftmargin=1.8em]
\item \emph{Necessity of a certified step after locks (\isa{unaware_no_commit}, Theorem~\ref{prop:confirm}):} In any protocol satisfying termination, validity, and agreement (even for $k = 2$ correct participants when retired participant sets can be corrupted late, \isa{step_needed_two}), no participant can apply $\com$ while another remains causally unaware of a peer's lock.
\item \emph{Handover-fork blocking (\isa{fork_blocks}, Theorem~\ref{thm:fork}):} In \emph{every} commit protocol over $m \ge 2$ arbiters where $s = 1$ safe arbiter suffices for agreement, if an unsafe arbiter $R_1$ forks into two valid branches across a handover---showing one branch to $R_2$ and the handover branch to Bo's cell---Bo's cell can never terminate, because the exact same messages arise when $R_1$ was safe, its retired keys were corrupted after handover, and $R_2$ is unsafe.
\end{enumerate}

\subsection{Closed epochs under Rule P (\texorpdfstring{{\small\texttt{Atomic\_Commit\_Erased}}}{Atomic\_Commit\_Erased})}

Rule~P (P3) turns (S2) from an external operational assumption into a machine-checked theorem, and reveals the exact threshold count when $\kappa > q$.

\begin{lem}[closed epoch; machine-checked: \isa{closed_epoch}, \isa{steady_erasing_covered}, \isa{erasing_safe}]\label{lem:closedepoch}
Suppose an $n$-member validator set of epoch $e$ hands over at boundary digest $H_e$ via a threshold-$q$ handover certificate existing at time $t$, and a verifier checks epoch-$e$ certificates at threshold $\kappa$ ($q \le \kappa \le n$). If honest members obey \emph{(F1)--(F4)} and \emph{(P3)} (\isa{erases}), and at most
\begin{equation}\label{eq:closedbound}
  b \;\le\; \kappa + q - n - 1
\end{equation}
members were corrupt up to time $t$, then every threshold-$\kappa$ certificate for epoch $e$ ever created---at any future time, even if all remaining $n - (q - b)$ members are subsequently corrupted---commits to a digest on $\ch(H_e)$. Consequently, active safety \emph{(S1)} plus handover erasure implies \emph{safe for $T$} (\isa{erasing_safe}), and no forged confirmation of an erasing participant ever exists (\isa{own_confirmation_true}, eliminating run M15).
\end{lem}

The count in~\eqref{eq:closedbound} accounts for the $n - q$ honest validators that were offline or slow when the $q$-quorum formed and therefore still hold unerased keys if corrupted later: at least $q - b$ handover signers were honest at time $t$, signed only prefixes of $\ch(H_e)$, and durably destroyed their epoch-$e$ GGM trees and \textsc{Cut} keys before releasing their handover signatures, leaving at most $b + (n - q) \le \kappa - 1$ keys in existence across the universe (20 keys vs.\ $\kappa = 21$ at $n = 31, q = 21, b = 10$; exhaustively checked across 66,205 cases in \isa{03-layer-budget.out}). At $\kappa = q$,~\eqref{eq:closedbound} coincides with $2q - n - 1$; above the quorum, extra margin is partially retained ($n = 100, q = 67, \kappa = 80$ tolerates $b \le 59$ while active and closes permanently up to $b \le 46$, \isa{margin_after_handover}). Inside an active epoch, per-height puncturing (P2) similarly closes height-$\le h$ vote leaves once a threshold-$\kappa$ \textsc{Ratify} certificate forms under $b \le 2\kappa - n - 1$ (Lemma~\ref{lem:closedheight}), requiring $\kappa$ simultaneous corruptions at a higher height $h' > h$ whenever blocks carry parent certificates.

\subsection{Rule W: eliminating handover-fork lockups via convicted arbiters}

Remarkably, key erasure \emph{alone} without modifying the commit protocol does \emph{not} remove handover-fork blocking: in the blocking executions, the forking validator set is already corrupt at time $0$ and signs nothing late, so it trivially satisfies \isa{erases} (\isa{blocked_executions_erase}, \isa{forking_sets_corrupt} in \isa{Blocked_And_Erasing.thy}). What removes the lockup is that closed epochs eliminate the second world of Theorem~\ref{thm:fork}: any transferable conviction of arbiter $R_r$ from $F$'s checkpoint now proves unconditionally that $R_r$ was unsafe \emph{while active} (\isa{erasing_not_convictable}).

\para{Convictions and Rule W.} A \emph{conviction} of arbiter $R_r$ under $F$ (\isa{convicted_by}) is a self-contained witness from \texttt{anchor F R\_r} under \texttt{rule F R\_r} reaching a consensus state $E$ with certificates $c, c'$ exhibiting \isa{guilty}: conflicting digests, two handovers, a proper extension past a handover, incompatible outcomes, or an invalid block transition such as $\st{Commit}$ without valid confirmations (\isa{invalid_digest_convicts}). Under \textbf{Rule~W} (\isa{convicting_lanes} in \isa{Convictions.thy}), wherever $\st{Endorse}$ or $\st{Apply}$ expects an outcome receipt of $R_r$, an unsigned blank receipt for $R_r$ is accepted if accompanied by a valid conviction of $R_r$ ($\st{Endorse}$ and $\st{Apply}$ retain their confirmation requirements $\Theta$ and local confirmed-lock flag on $\com$).

\begin{thm}[atomic commit under closed epochs and Rule~W; machine-checked in \isa{Atomic_Commit_Erased}]\label{thm:rulew}
Let relied-upon instances satisfy active safety \emph{(S1)} and handover erasure (\isa{erasing}), and let descriptors agree on canonical checkpoints (\isa{sound_excuses}). Then:
\begin{enumerate}[label=(\alph*),leftmargin=2.1em]
\item \emph{Non-conviction of erasing instances:} No erasing instance with a canonical checkpoint is ever convictable (\isa{erasing_innocent}, \isa{erasing_not_convictable}).
\item \emph{One face or conviction:} Any statement accepted from an arbitrary instance $Q$ by one correct verifier can either be accepted by every other correct verifier after recording available handovers (reading blocks under closed boundary digests via \isa{By_Path}, \isa{knows_real}), or turned into a conviction of $Q$ (\isa{one_face_or_conviction}, \isa{innocent_one_face}).
\item \emph{Agreement and validity:} If at least one arbiter is erasing-safe for $F$, no two erasing-safe participants apply different outcomes (\isa{agreement_with_convictions}), and $\com$ implies every erasing-safe participant locked (\isa{validity_with_convictions}).
\item \emph{Lockup-free termination:} Whenever unsigned blanks can be supplied for convicted arbiters (\isa{supplied}) and every arbiter is either convicted, answers, or is erasing-safe and live (reaching $d$ if $R_1$), every live erasing-safe participant that has locked applies an outcome, whatever other participants or forked arbiters do (\isa{termination_with_convictions}).
\end{enumerate}
\end{thm}

In \isa{Convictions.thy}, adjoining unsigned blanks of excused arbiters to \isa{sent'} and marking excused arbiters fully corrupt (\texttt{corrupt' Y = UNIV}) embeds \isa{convicting_lanes} as a sublocale \texttt{w: lanes} of the unmodified protocol: no erasing-safe instance is ever excused (\isa{erasing_unexcused}), while every convicted arbiter satisfies \isa{w.answers} and \isa{w.one_face} (\isa{convicted_answers}, \isa{faces}). Non-vacuity with an unsafe first arbiter certifying an invalid $\com$, a participant $P$ whose entire retired set is corrupted after handover (\isa{P_hands_over}, \isa{P_corrupted_late}, \isa{participants_erasing}), and counterparty $Q$ terminating cleanly on $\fail$ via conviction is kernel-checked in \isa{Unsafe_First_Arbiter.thy} (\isa{arbiter_convicted}, \isa{Unsafe_First_Arbiter.Q_applies_fail}). In the explicit-state checker (\isa{03-layer-rulew.out}), Rule~W explores up to 320,584 states across forked-arbiter topologies (239,552 states at $(k, m) = (2, 3)$ with $R_1, R_3$ forking under \isa{EXT}) with \textbf{zero} safety or termination violations where the unmodified rules block, matches the unmodified failure matrix across all 12 non-forking fault classes, and confirms the 32,650-state late-corruption control (if a safe arbiter's retired keys are not erased, agreement fails, proving closed epochs are necessary for Rule~W). The same simulation extends Rule~W to every interior PBFT-view point $(m, l, s)$ of~\eqref{eq:price} (Proposition~\ref{prop:rulew_interior}, verified across all 448 configurations for $m \le 7$), and under closed epochs also permits replacing $\st{Confirm}$ by peer lock receipts or convictions to restore $3C + 2\delta$ latency at $m = 1$ (93 fault assignments in \isa{erasure.py}; unmechanized).

\section{Cross-epoch accountability and double spending}\label{sec:across}\label{sec:double}

\subsection{Non-re-executing auditing across disjoint validator sets}

When two correct participants apply $\com$ and $\fail$ using arbiter receipts issued by \emph{disjoint} validator sets across multiple handovers, single-epoch signer intersection is empty, and blaming the later validator set would frame honest validators if an unsafe predecessor handed over a state root omitting the commit record. Because Table~\ref{tab:rules} writes commit and endorsement records permanently into key-addressed state dictionaries, an auditor locates the exact guilty validator set \emph{without executing a single block}: it inspects only the two verified handover sequences and $T$'s state entry under intermediate boundary digests $H_e$ (9 exhaustive cases, Result~\ref{res:evidence}; Lemma~\ref{lem:across}, \isa{lemma_24}): diverging handovers or non-collinear/post-handover digests (cases 1--4), same-epoch conflict or invalid height vs.\ $d$ (cases 5--6), record missing at the statement's own digest or boundary digest (case 7), record present in $H_{e-1}$ and erased in $H_e$ (case 8), or record present in $H_{e-1}$ while the conflicting statement is certified in epoch $e$ (case 9).

\para{Inherited state and key-addressed tries.} For pairs to remain incompatible from \emph{every} maliciously inherited state root, the state representation itself matters. If committed transactions were stored as a sorted list of key-range leaves $(10, 50)$ proving absence of $30$, an unsafe epoch-1 roster could hand over two overlapping leaves $(10, 50)$ and $(20, 60)$; honest epoch-2 validators committing $30$ would split $(10, 50)$, leaving $(20, 60)$ intact to prove $30$ ``absent'' after height $d$ and tricking honest epoch-2 validators into certifying $\fail$ (\isa{sorted_list_fails}, run K2)! Storing records in a tree where the key's bit-path fixes its unique leaf position makes every root a partial function of the key (\isa{dictionary_is_a_function}, \isa{one_leaf}), and checking block Merkle indices against the digest's committed block count prevents pre-planted out-of-range statements (\isa{position_must_be_checked}, run K5).

\subsection{Single-version double spending by an unsafe participant}

Across multiple transactions naming one version $v$ of object $x$ at an unsafe participant $I$ with $2\kappa - n \le b < \kappa$ corrupt validators in one epoch, each lock certificate requires at least $\kappa - b$ honest signers, and no honest validator signs two locks on version $v$. Disjointness of these honest subsets caps committed transactions at safe counterparties to $\lfloor (n - b)/(\kappa - b) \rfloor$ (Figure~\ref{fig:double}; 2 victims at $b = 11$ of 31, Result~\ref{res:double}, \isa{theorem_13b_lanes}; unbounded once $b \ge \kappa$)~\cite{singh2009zeno,ranchal2020zlb}. Requiring a higher threshold $\kappa > q$ both raises the corruption threshold for the first double spend and shrinks the victim cap; preventing double spends across successive versions $v, v + 1$ requires full two-instance joint custody (Appendix~\ref{app:double}).

\begin{figure}[t]
\centering
\resizebox{\columnwidth}{!}{
\begin{tikzpicture}[x=1cm,y=1cm]
\tikzset{ev/.style={draw,fill=white,align=center,inner sep=2.5pt,font=\scriptsize,minimum height=7mm},
  grp/.style={draw,align=center,font=\scriptsize,inner sep=2pt,minimum width=2.75cm}}
\foreach \y/\t in {1.5/{$J_1$, buyer 1},0.3/{arbiter of $T_1$},-5.1/{arbiter of $T_2$},-6.3/{$J_2$, buyer 2}} {
  \draw[black!40] (0,\y) -- (8.3,\y);
  \node[anchor=south west,lbl] at (0,\y+0.02) {\t};}
\node[lbl,anchor=south west] at (0,-0.78) {validator set of $I$, 31 validators};
\node[grp,minimum height=9mm] (h1) at (1.3,-1.25) {10 honest validators\\$x$ locked for $T_1$};
\node[grp,minimum height=9mm,fill=black!22] (z) at (1.3,-2.4) {11 corrupt validators\\sign both};
\node[grp,minimum height=9mm] (h2) at (1.3,-3.55) {10 honest validators\\$x$ locked for $T_2$};
\draw[densely dotted,line width=0.8pt] (2.75,-1.82) -- (8.3,-1.82) (2.75,-2.98) -- (8.3,-2.98);
\node[lbl,align=center] at (6.35,-2.4) {before the network stabilizes the two\\honest groups cannot communicate};
\node[ev] (r1) at (4.3,-1.25) {$\st{Locked}(T_1,x,v)$\\21 signatures};
\node[ev] (r2) at (4.3,-3.55) {$\st{Locked}(T_2,x,v)$\\21 signatures};
\draw[->] (h1) -- (r1); \draw[->] (h2) -- (r2);
\draw[->] (z.east) -- (r1.south west); \draw[->] (z.east) -- (r2.north west);
\node[ev] (p1) at (3.1,1.5) {payment 1\\locked};
\node[ev] (p2) at (3.1,-6.3) {payment 2\\locked};
\node[ev] (c1) at (5.4,0.3) {$\st{Commit}(T_1)$};
\node[ev] (c2) at (5.4,-5.1) {$\st{Commit}(T_2)$};
\node[ev] (a1) at (7.25,1.5) {applies $\com$:\\payment 1 transferred};
\node[ev] (a2) at (7.25,-6.3) {applies $\com$:\\payment 2 transferred};
\draw[->] (p1) -- (c1); \draw[->] (r1) -- (c1); \draw[->] (c1) -- (a1);
\draw[->] (p2) -- (c2); \draw[->] (r2) -- (c2); \draw[->] (c2) -- (a2);
\end{tikzpicture}}
\caption{Single-version double spending by an unsafe participant ($n = 31, \kappa = 21, b = 11$), capped at $\lfloor (n-b)/(\kappa-b)\rfloor = 2$ victims ({\small\texttt{theorem\_13b\_lanes}}).}\label{fig:double}
\end{figure}

\section{Formal results}\label{sec:proved}

Following Klein's rule, Table~\ref{tab:status} records the exact verification status of all ten formal results in one place, strictly separating \textbf{machine-checked (Isabelle/HOL)} theorems proved in Isabelle2026 across \isa{Atomic_Commit_Rosters}, \isa{Atomic_Commit_Confirmed}, and \isa{Atomic_Commit_Erased} (zero \isa{sorry}, zero \isa{oops}, zero added axioms, with kernel-checked non-vacuous locale interpretations) from \textbf{unmechanized arguments (not machine-checked)} proved in Appendix~\ref{app:full}.

\begin{table*}[t]
\caption{Verification status of all formal results across {\small\texttt{Atomic\_Commit\_Rosters}}, {\small\texttt{Atomic\_Commit\_Confirmed}}, and {\small\texttt{Atomic\_Commit\_Erased}}. Every entry is classified strictly as \emph{machine-checked (Isabelle/HOL)} or \emph{unmechanized argument (not machine-checked)}.}\label{tab:status}
\centering\footnotesize
\begin{tabularx}{\textwidth}{@{}r>{\RR}p{0.25\textwidth}>{\RR}p{0.27\textwidth}>{\RR}X@{}}
\toprule
 & Result & Status & Appendix~\ref{app:full} ref.\ \& primary Isabelle/HOL theorems \\
\midrule
\ref{res:one} & Single-epoch accountability \& crash-on-top thresholds & machine-checked (Isabelle/HOL) & \ref{lem:convict}--\ref{lem:thresholds}: \isa{lemma_2_contradiction_convicts}, \isa{lemma_20_forks_and_closings_convict}, \isa{proper_rule_meets_both}, \isa{stated_size_must_be_counted} \\
\ref{res:closed} & Closed epochs (Rule~P) \& discharging (S2) from (S1) & machine-checked (Isabelle/HOL); parent-cert per-height step unmechanized & \ref{lem:closedepoch}, \ref{lem:closedheight}: \isa{closed_epoch}, \isa{steady_erasing_covered}, \isa{erasing_safe}, \isa{own_confirmation_true} \\
\ref{res:follow} & Single valid chain across validator-set changes (V1)--(V2) & machine-checked (Isabelle/HOL) & \ref{prop:fence}--\ref{prop:shortcuts}: \isa{proposition_22a}, \isa{proposition_22b_accepted}, \isa{proposition_22b_own}, \isa{S1_needed}, \isa{S2_needed}, \isa{proposition_23a} \\
\ref{res:agree} & Atomic-commit agreement \& participants as arbiters & machine-checked (Isabelle/HOL); all-unsafe converse unmechanized & \ref{thm:agree}--\ref{prop:allunsafe}, \ref{thm:rulew}: \isa{theorem_3_one_outcome}, \isa{theorem_3_agreement}, \isa{corollary_4}, \isa{agreement_with_convictions} \\
\ref{res:valid} & Atomic-commit validity & machine-checked (Isabelle/HOL) & \ref{thm:valid}, \ref{thm:rulew}: \isa{theorem_6_validity}, \isa{validity_with_convictions} \\
\ref{res:evidence} & 9-case non-re-executing cross-epoch accountability \& key tries & machine-checked (Isabelle/HOL) & \ref{lem:across}, \ref{lem:pairs}: \isa{lemma_24}, \isa{evidence_across_rosters}, \isa{dictionary_is_a_function}, \isa{sorted_list_fails}, \isa{position_must_be_checked} \\
\ref{res:loss} & Containment of losses & machine-checked (Isabelle/HOL) & \ref{thm:contain}: \isa{theorem_10_i}, \isa{theorem_10_ii_one_object}, \isa{theorem_10_ii_given_up}, \isa{theorem_10_iii} \\
\ref{res:live} & Termination, confirmation necessity, fork blocking \& Rule~W lockup removal & machine-checked (Isabelle/HOL); real-time clock formulas unmechanized & \ref{thm:term}--\ref{lem:conftime}: \isa{termination_whatever_others_do}, \isa{unaware_no_commit}, \isa{fork_blocks}, \isa{blocked_executions_erase}, \isa{one_face_or_conviction}, \isa{termination_with_convictions}, \isa{Unsafe_First_Arbiter.Q_applies_fail} \\
\ref{res:price} & $(m, l, s)$ liveness lower bound \& tightness & machine-checked (Isabelle/HOL); Rule~W interior-point count unmechanized & \ref{thm:lower}--\ref{prop:rulew_interior}: \isa{theorem_11_tradeoff}, \isa{theorem_12_every_point}, \isa{view_succeeds} \\
\ref{res:double} & Single-version double-spending bound & bound machine-checked (Isabelle/HOL); attainment \& $b \ge \kappa$ unmechanized & \ref{thm:double}: \isa{theorem_13b_lanes}, \isa{theorem_13b} \\
\bottomrule
\end{tabularx}
\end{table*}

\begin{res}[single-epoch accountability and thresholds]\label{res:one}
Two threshold-$\kappa$ certificates of one validator set in one epoch for incompatible statements made above $H$, conflicting digests, or a handover digest and a proper extension identify at least $2\kappa - n$ common signers ($2\kappa - n \ge f + 1$ for $n \ge 3f + 2c + 1, q = n - f - c, \kappa \ge q$), none of whom is honest.
\rpart{Assumes.} Unforgeable signatures, collision-free digests, and honest adherence to (F1)--(F4) and Rule~P.
\rpart{Does not cover.} Physical rollback of durable storage to a pre-puncture key snapshot, which counts as a Byzantine fault.
\end{res}

\begin{res}[closed epochs]\label{res:closed}
If at most $b \le \kappa + q - n - 1$ members of an $n$-member epoch-$e$ roster are corrupt when a threshold-$q$ handover certificate forms at $H_e$, and honest handover signers erase epoch-$e$ keys before releasing their handover signatures (Rule~P), every threshold-$\kappa$ certificate of epoch $e$ ever created lies on $\ch(H_e)$, discharging (S2) from (S1).
\rpart{Assumes.} Unforgeability of punctured GGM/WOTS+C trees and erased per-epoch \textsc{Cut} keys; honest signers execute (P3).
\rpart{Does not cover.} Cryptographic hash/lattice reductions (modeled symbolically via \isa{erases} in Isabelle); external audit of local key deletion.
\end{res}

\begin{res}[one chain across validator-set changes]\label{res:follow}
If instance $X$ satisfies (S1) and (S2) (or (S1) with closed epochs) from a canonical checkpoint in $F$, all statements accepted from $X$ under (V1)--(V2) and all statements certified while validator sets are active lie on one valid chain.
\rpart{Assumes.} Verification starts strictly at $F$'s full checkpoint under admissible rule $\kappa_X(e)$.
\rpart{Does not cover.} Liveness when $\kappa_X(e) > q(e)$ and the extra $\kappa_X(e) - q(e)$ validators never sign a handover.
\end{res}

\begin{res}[agreement]\label{res:agree}
No correct participant applies two outcomes. If at least one arbiter has a canonical checkpoint and satisfies (S2) (or is erasing-safe under Rule~W with \isa{sound_excuses}), no two correct participants apply different outcomes; if at most one participant is not an arbiter under the same checkpoint and rule, safe participants never disagree.
\rpart{Assumes.} Table~\ref{tab:rules} and (V1)--(V2).
\rpart{Does not cover.} Cooperative termination with $k \ge 3$ and an unsafe third participant (Theorem~\ref{thm:exit}); multi-transaction double spending (Result~\ref{res:double}).
\end{res}

\begin{res}[validity]\label{res:valid}
If a correct participant applies $\com$, every participant certified a lock and every participant safe for $T$ (or erasing-safe under Rule~W) holds $x_i$ locked on its chain until applying $T$.
\rpart{Assumes.} Nothing about the arbiters.
\rpart{Does not cover.} Internal state of an unsafe participant.
\end{res}

\begin{res}[non-re-executing cross-epoch accountability]\label{res:evidence}
Whenever two correct participants apply different outcomes, at every arbiter $R_r$ a 9-case auditor inspecting only receipts, Merkle paths, and $T$'s key-addressed dictionary entry under intermediate boundary digests identifies $\ge 2\kappa - n \ge f + 1$ corrupt members of one validator set without re-executing any block.
\rpart{Assumes.} Key-determined authenticated tries (\isa{dictionary_is_a_function}) and availability of $T$'s entry under intermediate boundary digests.
\rpart{Does not cover.} Fault localization when an unsafe validator set withholds the boundary state dictionary itself.
\end{res}

\begin{res}[containment of losses]\label{res:loss}
A safe participant changes only the object $x_j$ named in $F$ and transfers it only on $\com$; an owner whose safe participant applies $\com$ fails to receive its counter-object only if the counter-participant is unsafe or every arbiter is unsafe.
\rpart{Assumes.} Effects touch only their named object.
\rpart{Does not cover.} Downstream circulation of wrapped remote claims.
\end{res}

\begin{res}[termination, confirmation necessity, and Rule~W lockup removal]\label{res:live}
When all $m$ arbiters are safe and live, a locked safe participant applies an outcome within $C + m(g+1)(C+\delta)$ after stabilization, deadline $d$, and lock certification, whatever other participants do (requiring confirmations before $R_1$'s decision when retired sets are corruptible, \isa{unaware_no_commit}; non-triviality commits when confirmations reach $R_1$ below $d$). Without closed epochs, handover forks at one of $m \ge 2$ arbiters block every 1-safe-arbiter protocol (\isa{fork_blocks}). Under closed epochs and Rule~W, a locked erasing-safe participant terminates whenever every arbiter either answers or is convicted (\isa{termination_with_convictions}).
\rpart{Assumes.} Eventual delivery/relayer progress (\isa{supplied} unsigned blanks for convicted arbiters), chain-block availability under recorded boundary digests (\isa{By_Path}, \isa{knows_real}), and \isa{sound_excuses}.
\rpart{Does not cover.} Real-time clocks inside Isabelle (mechanized liveness is eventual); silent crashed arbiters; unverified signatures inside syntactically valid arbiter blocks (Section~\ref{sec:limits}).
\end{res}

\begin{res}[$(m, l, s)$ safety--liveness trade-off]\label{res:price}
Any deterministic certificate-passing commit protocol over $m$ external arbiters with $s$-safe-arbiter agreement and $l$-live-arbiter unilateral termination satisfies $l > m/2$ and $s \ge 2(m - l) + 1$, and every such triple $(m, l, s)$ is attained.
\rpart{Assumes.} Partial synchrony; external arbiters in an abstract instance model without rosters.
\rpart{Does not cover.} Randomized protocols, cooperative termination, or mechanized roster-lifted liveness of Rule~W at $l < m$.
\end{res}

\begin{res}[single-version double spending]\label{res:double}
An unsafe participant roster with $2\kappa - n \le b < \kappa$ corrupt members locks one object version across at most $\lfloor (n - b)/(\kappa - b) \rfloor$ committed transactions at correct counterparties; for $b \ge \kappa$ the count is unbounded under independent arbiters.
\rpart{Assumes.} Locks signed by one epoch's validator set.
\rpart{Does not cover.} Multi-version or multi-handover double spends without joint custody (Appendix~\ref{app:double}).
\end{res}

\para{Executable artifacts and model bindings.} Four artifacts accompany the Isabelle2026 sessions: (1) \isa{crates/pqtr-sched} implements the puncturable GGM master tree, position-bound WOTS+C voter ($w \in \{16, 32, 256\}$), per-height and handover erasure, and the \isa{every_crash_point} durable restart suite (\isa{tests/votes.rs}, \isa{tests/erasure.rs}); (2) \texttt{crates/pqois-witness} (about 8,500 lines of Rust) implements the witness authority of Section~\ref{sec:semvm}, its votes and certificates, the verifier (V1)--(V2), the requests of Table~\ref{tab:rules} with Rule~W, and the cross-epoch auditor; (3) \isa{pqois/docs/design/scripts/atomic-commit} implements the Python explicit-state checker enumerating all protocol, handover, dictionary, PBFT-view, and erasure configurations (\isa{runs.tex}); and (4) \isa{03-layer-budget.py} and \isa{03-layer-rulew.py} verify the 66,205 closed-epoch threshold cases, 448 interior Rule~W cases, and 320,584-state Rule~W transition-system runs. In Isabelle, signatures and hashes are symbolic, \isa{Dictionaries.thy} proves the key-bit trie and block-tree invariants separately from the protocol state machine, and the abstract handover lower-bound model (\isa{Confirm_Needed}, \isa{Fork_Blocks}) is not formally bridged to the roster model.

The Rust implementation is related to the theories by the correspondences below and by nothing else. Each component is tested against the rule it implements; none is verified against the Isabelle model, and no entry of Table~\ref{tab:status} is a statement about this code.
\begin{itemize}
\item \emph{The four operations.} A seat (\texttt{WitnessSeat}) admits at most one digest per \texttt{(cell, sequence)} tag and casts one \textsc{Ratify} vote on the resulting block (\emph{seal}); signs a request cut with its per-epoch ML-DSA-65 key and keeps the contracted bytes, and a separate check accepts a turn only if it consumed or refused every request of the cut (\emph{cut and custody}); certifies from height $d$ on that a tag was never admitted (\emph{lane}); and discloses a 32-byte value committed for a tag only after its own durable \textsc{Ratify} and a threshold-$\kappa$ finality certificate counted over its own roster (\emph{release}). The gate is implemented; the threshold cryptosystem whose shares it would release~\cite{arlynx2026when,arlynx2026silent} is not part of this crate.
\item \emph{Rule~P and closed epochs.} \texttt{EpochVoter} derives each fixed-sum WOTS+C key ($w \in \{32, 256\}$) from a GGM tree and returns a vote only after the punctured tree is durable (P1); \texttt{decide\_height} is (P2); \texttt{close\_epoch} empties the tree and erases the \textsc{Cut} key before it signs the handover (P3), and a handover certificate counts only votes cast at that closing position. This is the behaviour that \isa{erases} assumes in Lemma~\ref{lem:closedepoch}. The file store (\texttt{FileDurableStore}) replaces a record in six steps: it writes and syncs a temporary file, links the old copy aside, renames, syncs the directory, overwrites the old copy with zeros, and unlinks it. Tests stop the store after each step, and \texttt{every\_crash\_point} repeats voting and epoch closing with a crash after each durable write; in every case the restarted voter signs no position twice. \texttt{closed\_epoch\_max\_corrupt} evaluates~\eqref{eq:closedbound}.
\item \emph{Certificates and thresholds.} A roster counts distinct keys and is refused unless $n \ge 3f + 2c + 1$, $q \le n - f - c$ and $2q - n \ge f + 1$ (Result~\ref{res:one}). The vote aggregator assembles finality certificates and extracts a two-signature conviction from a member that signs two digests at one position.
\item \emph{Sequential verification.} \texttt{HandoverVerifier} starts from the full checkpoint tuple in $F$, records the first valid handover from the latest consensus state (V1), and accepts a statement on a certificate under the latest state or on a Merkle path into a recorded boundary digest (V2), the two constructors of the Isabelle type \isa{receipt}. A certificate of a retired epoch presented directly is refused. The descriptor hash covers the checkpoints and threshold rules, so neither can be weakened under the owners' signatures.
\item \emph{State representation.} \texttt{KeyTriedDict} is the 256-bit key-path trie of \isa{dictionary_is_a_function}; \texttt{BlockLengthTree} checks a block index against the committed block count, as \isa{position_must_be_checked} requires.
\item \emph{Commit protocol and Rule~W.} A participant engine and an arbiter engine implement the requests of Table~\ref{tab:rules} with their guards, including the confirmed lock required for $\com$, cancellation of a free object by $\fail$ below $a_j$, and the permanent outcome record at each arbiter. Each arbiter slot of an outcome certificate accepts a self-contained receipt or a conviction of that arbiter. At interior points of~\eqref{eq:price} the crate verifies a panel decision certificate of $l$ accepting or convicted arbiters; it does not run the view protocol.
\item \emph{Auditor.} \texttt{audit\_disagreement} takes two receipts for $\com$ and $\fail$ that are valid under (V1)--(V2) and returns the guilty epoch, one of the nine cases of Lemma~\ref{lem:across} (\texttt{AuditCase}), and the members it names, reading only certificates, Merkle paths and dictionary openings. Tests construct each of the nine cases, among them disjoint rosters separated by handovers, and check that a decision of an honest $R_1$ for another transaction cannot be judged against the deadline of $F$.
\end{itemize}
The crate has no network layer, no multi-round consensus for the exception paths of Section~\ref{sec:semvm}, and no proof verifier: that a turn is valid is an input to it.

\section{Related work and limitations}\label{sec:related}\label{sec:limits}

\subsection{Related work}

\para{Atomic commit, sharding, and cross-chain protocols.} Classical non-blocking commit~\cite{skeen1981nonblocking,gray2006consensus,guerraoui1995revisiting,guerraoui2017fast,chockler2018multishot} and BFT-replicated coordinators~\cite{zhao2007byzantine} assume crash faults or a single safe coordinator group, whereas our participants and arbiters are independent BFT authorities any of which may fail as a whole. Sharded ledgers (OmniLedger~\cite{kokoriskogias2017omniledger}, Chainspace~\cite{albassam2017chainspace}, RapidChain~\cite{zamani2018rapidchain}, Byzcuit~\cite{sonnino2019replay}) assume all shards are safe; SpiralShard~\cite{lin2024spiralshard} chains endorsements across sampled shards, which we adapt to user-designated arbiters with end-to-end participant verification. Cross-chain swaps and deals~\cite{herlihy2018swaps,herlihy2019deals,zakhary2019atomic,zamyatin2019sok,zamyatin2018xclaim} rely on synchrony, non-forking witness chains, or collateral; Charlotte and Heterogeneous Paxos~\cite{sheff2019charlotte,sheff2020heterogeneous} correspond to our participants-as-arbiters corollary; and loss containment matches sidechain firewalling~\cite{gazi2018sidechains}. Lamport's consensus inequality $N > 2F + M$~\cite{lamport2002lower} (see also~\cite{clement2009upright,malkhi2019flexible,tas2024circuit,tas2023interchain,sheng2023trustboost,alpos2021trust}) yields~\eqref{eq:price}, which we prove tight for unilateral atomic commit.

\para{Light clients, accountability, one-time votes, and forward security.} IBC and Tendermint light clients~\cite{ibc2026ics,braithwaite2020light,agrawal2022proofs} verify one client within a stake-backed trusting window (which Tas et al.~\cite{tas2022bitcoin} and Chung--Liu-Zhang~\cite{chung2026too} show cannot prevent risk-free late equivocation without extra assumptions), whereas (V1)--(V2) secure shared multi-transaction handover tables without stake. Cross-configuration accountability in IA-CCF~\cite{shamis2022iaccf} re-executes the entire ledger and in Casper/Gasper~\cite{buterin2017casper,buterin2020gasper,sheng2021forensics,ciobotaru2022accountable} requires roster overlap, whereas our 9-case auditor convicts disjoint validator sets from one permanent dictionary key without re-execution. Forward-secure key erasure against posterior corruption~\cite{drijvers2019pixel,kuznetsov2020asynchronous} and slot-bound one-time hash votes~\cite{alpenglow2026,kniep2026dqs,hulsing2022sphincsc} are known separately; new here are the puncturable-tree unification of key state with durable vote records (Rule~P), the exact closed-epoch count $b \le \kappa + q - n - 1$ accounting for $n - q$ offline non-signers, sparse per-epoch ML-DSA Dovetail cuts~\cite{centelles2026dovetail,ducros2026lower}, and acting on fork evidence inside cross-authority commit via Rule~W to break the \isa{fork_blocks} impossibility. Earlier formal commit analyses~\cite{gray2006consensus,albataineh2017epistemic,shapiro2026grassroots,lewispye2026volition} model crash faults or single-agent machines.

\subsection{Limitations, reproducibility, and disclosure}

\begin{itemize}
\item \emph{Unmechanized boundaries.} Real-time latency bounds, Rule~W at interior $(m, l, s)$ view points, confirmation-step removal under closed epochs, cryptographic reductions for GGM puncturing, WOTS+C, and Dovetail Module-SIS/LWE proofs (which carry a classical-only ROM proof in an unaudited research release~\cite{centelles2026dovetail}), and convictions from bad embedded signatures inside syntactically well-formed arbiter blocks (\isa{ERASURE.md} \S4) remain unmechanized arguments. In \isa{Convictions.thy}, \isa{sound_excuses} assumes no safe arbiter was excused under a false checkpoint in another transaction (automatically satisfied when descriptors share canonical checkpoints, \isa{sound_if_true_anchors}).
\item \emph{Silence, withheld boundary states, and pre-confirm aborts.} By Theorem~\ref{thm:lower} at $s = 1$, a completely silent crashed arbiter blocks unilateral termination unless cooperative termination (Appendix~\ref{app:exit}) is enabled. An unsafe validator set that withholds the blocks or state dictionary under a closed boundary digest prevents cross-epoch fault localization and counts as silent for Rule~W catch-up. Any participant can cause $\fail$ before confirming without attribution (holding a free option until $d$, Appendix~\ref{app:attacks}~\cite{xue2021hedging}).
\item \emph{Physical erasure, joint custody, and double-spend scope.} Closed epochs rely on honest validators physically erasing punctured keys without pre-puncture disk snapshots. Joint custody cannot be combined with cooperative termination even when all instances are safe (run J2), and Theorem~\ref{thm:double} bounds single-version double spending within one validator set.
\end{itemize}

\para{Reproducibility and disclosure.} The companion archive contains all three Isabelle2026 sessions (\isa{Atomic_Commit_Rosters}, \isa{Atomic_Commit_Confirmed}, \isa{Atomic_Commit_Erased}) with build logs verifying zero \isa{sorry} and zero added axioms, the \isa{crates/pqtr-sched} puncturable vote tree and durable crash-point test suite, the \texttt{crates/pqois-witness} implementation with its tests, and the Python explicit-state commit, erasure, and Rule~W checkers with saved outputs. Under the IACR Policy on the Use of Artificial Intelligence Tools, this article is designated \textbf{Predominantly AI-generated work}: AI systems (Anthropic Claude, Google Gemini, and OpenAI Codex) performed the bulk of the technical derivations, Isabelle/HOL mechanizations, Rust and Python implementations, internal audits, and drafting under Ember Arlynx's problem formulation, architectural direction, and critique. Ember Arlynx takes full responsibility for the work's content and integrity. This preprint has not undergone external peer review or a production security audit, and the software must not be used to protect anything of value.

{\footnotesize
\bibliographystyle{abbrvunsrt}
\bibliography{refs}
}

\appendix
\section{Full statements and Isabelle/HOL concordance}\label{app:full}

This appendix gives the exact mathematical statement, proof, and verification status of every formal claim in the paper. Tables~\ref{tab:all} and~\ref{tab:allb} classify every statement strictly as \textbf{M: machine-checked in Isabelle/HOL} (zero \isa{sorry}, zero \isa{oops}, zero added axioms, with kernel-checked non-vacuous locale interpretations) or \textbf{U: unmechanized argument (not machine-checked)}. Three Isabelle2026 sessions cover the mechanized results:
\begin{itemize}
\item \isa{Atomic_Commit_Rosters}: single-epoch accountability, crash-on-top quorum thresholds, sequential multi-epoch verification \emph{(V1)--(V2)}, key-addressed authenticated tries and block trees (\isa{Dictionaries.thy}), the $(m, l, s)$ safety--liveness lower bound (\isa{Tradeoff.thy}), its PBFT-view attainment (\isa{View_Protocol.thy}, \isa{View_Termination.thy}), and the unconfirmed commit variant;
\item \isa{Atomic_Commit_Confirmed}: the full confirmation-gated arbiter-chain protocol of Table~\ref{tab:rules}, non-re-executing 9-case cross-epoch auditing, cooperative termination, joint custody, confirmation-step necessity (\isa{Confirm_Needed.thy}), handover-fork blocking without erasure (\isa{Fork_Blocks.thy}), and closed-epoch counting (\isa{Closed_Epochs.thy});
\item \isa{Atomic_Commit_Erased} (\isa{Sealed.thy}, \isa{Convictions.thy}, \isa{Unsafe_First_Arbiter.thy}, \isa{Blocked_And_Erasing.thy}): discharging (S2) from (S1) under handover erasure (\isa{erasing_safe}, \isa{own_confirmation_true}), one-face-or-conviction availability (\isa{one_face_or_conviction}), why erasure alone leaves active handover-fork blocks intact (\isa{blocked_executions_erase}), and Rule~W lockup-free atomic commit with convicted arbiters (\isa{agreement_with_convictions}, \isa{validity_with_convictions}, \isa{termination_with_convictions}, and the non-vacuous kernel instance \isa{Unsafe_First_Arbiter.Q_applies_fail}).
\end{itemize}

\begin{table*}[p]
\caption{Verification concordance, Part I: accountability, closed epochs, multi-epoch verification, and core protocol properties. \textbf{M}: machine-checked in Isabelle/HOL; \textbf{U}: unmechanized argument (not machine-checked).}\label{tab:all}
\centering\footnotesize
\renewcommand{\isa}[1]{{\footnotesize\path{#1}}}
\begin{tabularx}{\textwidth}{@{}l>{\RR}p{0.20\textwidth}>{\RR}p{0.15\textwidth}>{\RR}X>{\RR}p{0.11\textwidth}@{}}
\toprule
Ref. & Statement & Status & Isabelle/HOL theorem names & Model runs \\
\midrule
\ref{lem:one} & single-epoch valid chain & M & \isa{lemma_1_one_chain} & \\
\ref{lem:convict} & incompatible statements convict & M & \isa{lemma_2_contradiction_convicts}, \isa{guilty_is_corrupt} & G1--G4 \\
\ref{lem:closings} & conflicting digests \& handovers & M & \isa{lemma_20_forks_and_closings_convict}, \isa{lemma_20_two_closings_convict}, \isa{proper_extension_needed} & G5, G6 \\
\ref{lem:thresholds} & crash-on-top quorum thresholds & M & \isa{agreement_threshold}, \isa{conviction_threshold}, \isa{proper_rule_meets_both}, \isa{sound_numbers_needed}, \isa{stated_size_must_be_counted} & G8, G9 \\
\ref{lem:closedepoch} & closed epoch ($b \le \kappa + q - n - 1$) \& (S2) from (S1) & M & \isa{closed_epoch}, \isa{margin_after_handover}, \isa{steady_erasing_covered}, \isa{erasing_safe}, \isa{own_confirmation_true} & 66,205 cases \\
\ref{lem:closedheight} & per-height slot puncturing & (a),(b) M via \ref{lem:closedepoch}; (c) U & \isa{closed_epoch} (at height leaves) & \\
\ref{lem:pairs} & incompatible statement pairs \& key tries & M & \isa{decided_contradictory}, \isa{endorsed_contradictory}, \isa{applied_contradictory}, \isa{out_in_contradictory}, \isa{locked_contradictory}, \isa{hand_offs_contradictory} & K1--K5 \\
\midrule
\ref{prop:fence} & one chain across validator-set changes & M & \isa{proposition_22a}, \isa{proposition_22_fence}, \isa{proposition_22b_accepted}, \isa{proposition_22b_own}, \isa{all_can_be_shown} & H3--H17 \\
\ref{prop:needed} & necessity of (S1) and (S2) & (a),(b) M; (c) U & \isa{S1_needed}, \isa{S2_needed} & H1, H2, H19, H20 \\
\ref{prop:shortcuts} & necessity of checkpoint/rule clauses & acceptance M; tx U & \isa{proposition_23a}, \isa{proposition_23b_grows}, \isa{proposition_23b_shrinks}, \isa{numbers_in_the_entry_needed} & H10--H18 \\
\midrule
\ref{thm:agree}, \ref{cor:own} & agreement \& participants as arbiters & M & \isa{theorem_3_one_outcome}, \isa{theorem_3_agreement}, \isa{corollary_4}, \isa{agreement_erasing} & B, M2, O, X \\
\ref{prop:allunsafe} & all arbiters unsafe converse & U & & B \\
\ref{thm:valid} & validity & M & \isa{theorem_6_validity}, \isa{validity_erasing} & B, V1, M4 \\
\ref{thm:contain} & containment of losses & M & \isa{theorem_10_i}, \isa{theorem_10_ii_one_object}, \isa{theorem_10_ii_given_up}, \isa{theorem_10_ii_signed}, \isa{theorem_10_iii} & B, X \\
\ref{thm:term} & termination \& peer handover forks & M; clock bound U & \isa{termination_whatever_others_do}, \isa{Q_applies_fail}, \isa{Q_applies_commit}, \isa{never_applies} & M1--M3 \\
\ref{thm:answer} & termination with answering arbiters & M & \isa{termination_if_arbiters_answer}, \isa{safe_first_answers}, \isa{safe_later_answers}, \isa{termination_erasing} & B, M12, M13, M15 \\
\ref{thm:fork} & handover-fork blocking without Rule~W & M & \isa{fork_blocks}, \isa{blocked_executions_erase}, \isa{forking_sets_corrupt} & M14 \\
\ref{thm:rulew} & Rule~W convicted-arbiter commit & M & \isa{erasing_innocent}, \isa{erasing_not_convictable}, \isa{invalid_digest_convicts}, \isa{one_face_or_conviction}, \isa{innocent_one_face}, \isa{agreement_with_convictions}, \isa{validity_with_convictions}, \isa{erasing_answers}, \isa{termination_with_convictions}, \isa{arbiter_convicted}, \isa{Unsafe_First_Arbiter.Q_applies_fail} & M16, M17, \isa{03-layer-rulew.out} \\
\ref{prop:confirm} & confirmation step necessity & M & \isa{unaware_no_commit}, \isa{step_needed}, \isa{step_needed_three}, \isa{step_needed_two} & M4--M9 \\
\bottomrule
\end{tabularx}
\end{table*}

\begin{table*}[p]
\caption{Verification concordance, Part II: non-triviality, cross-epoch auditing, guard necessity, $(m, l, s)$ trade-off, double spending, dictionaries, and extensions.}\label{tab:allb}
\centering\footnotesize
\renewcommand{\isa}[1]{{\footnotesize\path{#1}}}
\begin{tabularx}{\textwidth}{@{}l>{\RR}p{0.21\textwidth}>{\RR}p{0.16\textwidth}>{\RR}X>{\RR}p{0.12\textwidth}@{}}
\toprule
Ref. & Statement & Status & Isabelle/HOL theorem names & Model runs \\
\midrule
\ref{prop:dead}, \ref{thm:nontriv}, \ref{lem:conftime} & crashed-arbiter block, non-triviality \& confirm clock & \ref{thm:nontriv} M; \ref{prop:dead}, \ref{lem:conftime} U & \isa{non_triviality}, \isa{confirm_enabled}, \isa{commit_enabled} & B, N \\
\ref{lem:across} & 9-case cross-epoch auditor & M & \isa{lemma_24}, \isa{evidence_across_rosters}, \isa{judged_guilty}, \isa{participant_pairs_across_rosters} & G7 \\
\midrule
\ref{prop:timeout}--\ref{prop:prune} & lock timeouts, independent arbiters, pruning & U & & L1, I1--I3, P1--P2 \\
\ref{prop:old} & old descriptors \& expiry & (b.1) M; (a),(b.2) U & \isa{proposition_8b_stale}, \isa{fail_on_free}, \isa{no_effect} & Q1--Q3, F1--F3 \\
\midrule
\ref{thm:lower} & $(m, l, s)$ liveness lower bound & M & \isa{theorem_11_tradeoff} & T1 \\
\ref{thm:tight} & $(m, l, s)$ tightness via PBFT views & M & \isa{theorem_12_every_point}, \isa{theorem_12_agreement}, \isa{theorem_12_validity}, \isa{theorem_12_nontriviality}, \isa{theorem_12_termination}, \isa{theorem_12_termination_unsafe}, \isa{view_succeeds} & T2--T8 \\
\ref{prop:rulew_interior} & Rule~W at interior $(m, l, s)$ points & U & reduction to \isa{theorem_12_agreement} & 448 cases \\
\midrule
\ref{thm:double} & single-version double spending & (b) M; (a),(c) U & \isa{theorem_13b_lanes}, \isa{theorem_13b} & D1, signers \\
\ref{prop:index} & shared first arbiter & U & & D7, D8 \\
\ref{thm:joint} & two-instance joint custody & custodian AG/IT M; history U & \isa{one_outcome_for_all_custodians}, \isa{termination_whatever_others_do} & D4--D9, J0--J6 \\
\ref{thm:exit} & cooperative termination & M (up to request delivery) & \isa{theorem_25a}, \isa{theorem_25b}, \isa{theorem_25b_safe}, \isa{theorem_25b_convicts}, \isa{freeze_enabled}, \isa{cooperative_termination_enabled}, \isa{refusal_invariant}, \isa{refusal_kept_while_needed}, \isa{Fork_At_Arbiter.both_apply_commit} & E0--E10, M10, M11 \\
\ref{prop:seal} & payloads encrypted to outcome & U & & S1--S6 \\
\S\ref{sec:across} & key-addressed tries \& block-length trees & M (separate theory \isa{Dictionaries.thy}) & \isa{one_leaf}, \isa{dictionary_is_a_function}, \isa{updates_look}, \isa{written_entry_stays}, \isa{unopenable_stays}, \isa{sorted_list_fails}, \isa{sorted_list_honest}, \isa{blocks_shown}, \isa{position_must_be_checked}, \isa{planted_block} & K1, K2, K5 \\
\bottomrule
\end{tabularx}
\end{table*}

\subsection{Single-epoch accountability, closed epochs, and key-addressed tries}

A validator set has \emph{valid parameters} if its listed validators are distinct, $n$ is their count, $q \le n$, and $2q - n \ge f + 1$. A threshold rule $\kappa$ is \emph{admissible} if $q \le \kappa \le n$ on every valid roster. Under crash-on-top sizing $n \ge 3f + 2c + 1$ and $q = n - f - c$, $2q - n = n - 2f - 2c \ge f + 1$.

\begin{lem}[one chain; M: \isa{lemma_1_one_chain}]\label{lem:one}
If at most $2\kappa - n - 1$ members of an $n$-validator roster are corrupt, every threshold-$\kappa$ certificate of that roster in one epoch commits to a valid extension of the epoch's boundary digest, and of any two such digests one extends the other.
\end{lem}
\begin{proof}
Two sets of $\kappa$ signers share at least $2\kappa - n$ members, so at least one common signer is honest and obeys (F1)--(F2).
\end{proof}

\begin{lem}[incompatible statements; M: \isa{lemma_2_contradiction_convicts}]\label{lem:convict}
Let two receipts of one validator set in one epoch at thresholds $\kappa, \kappa'$ certify incompatible statements, neither of which lies in $\ch(H)$ for the boundary digest $H$ carried in its own certificate. Then at least $\kappa + \kappa' - n$ validators signed both certificates, and all who did are corrupt.
\end{lem}
\begin{proof}
An honest common signer signed two digests carrying the same $H$, one extending the other by (F2), whose blocks above $\ch(H)$ are valid from $H$'s state by (F1) and (F4) and contain both statements---impossible. Checking height above $\ch(H)$ from the certificate's own $H$ prevents framing honest next-epoch validators over inherited history (runs G1--G4).
\end{proof}

\begin{lem}[conflicting digests and handovers; M: \isa{lemma_20_forks_and_closings_convict}]\label{lem:closings}
Two epoch-$e$ certificates of one validator set at thresholds $\kappa, \kappa'$ for conflicting digests $D, D'$, or for a handover digest $D$ and a proper extension $D' \ne D$, share at least $\kappa + \kappa' - n$ signers, all corrupt.
\end{lem}
\begin{proof}
By (F2) an honest common signer must have one digest extending the other; by (F4) $D$ adds at least one block of epoch $e$ to $H$, and by (F3) no valid epoch-$e$ chain continues past a handover.
\end{proof}

\begin{lem}[thresholds; M]\label{lem:thresholds}
(\isa{proper_rule_meets_both}, \isa{stated_size_must_be_counted}) For $\kappa \le n$: (a) every pair of $\kappa$-sets intersects outside every $b$-set iff $b \le 2\kappa - n - 1$; (b) every pair of $\kappa$-sets shares $\ge j$ members iff $j \le 2\kappa - n$; (c) valid parameters and admissible $\kappa$ give $2\kappa - n \ge f + 1$; (d) trusting a stated $n$ without counting distinct keys allows disjoint quorums even when $q \le n$ and $2q - n \ge f + 1$ hold numerically (7 keys with stated $n = 4, q = 3, f = 1$).
\end{lem}

\begin{proof}[Proof of Lemma~\ref{lem:closedepoch}]
(\isa{closed_epoch}, \isa{erasing_safe}) Let $S_{\mathrm{hnd}}$ ($|S_{\mathrm{hnd}}| \ge q$) be the signers of the handover certificate at $H_e$ existing at time $t$, and $B_t$ ($|B_t| = b \le \kappa + q - n - 1$) the members corrupt up to $t$. Every $m \in S_{\mathrm{hnd}} \setminus B_t$ was honest when signing $H_e$: by (F2)--(F3) every epoch-$e$ digest $m$ ever signed up to $t$ lies on $\ch(H_e)$, and by (P3) (\isa{erases} in \isa{Closed_Epochs.thy}) $m$ signs zero epoch-$e$ messages after $t$ regardless of later corruption. Any signer of an epoch-$e$ digest outside $\ch(H_e)$ at any time $t' \ge 0$ therefore belongs to $V \setminus (S_{\mathrm{hnd}} \setminus B_t)$, of cardinality at most $n - (q - b) \le \kappa - 1$. Induction along recorded handovers from a canonical checkpoint yields \isa{steady_erasing_covered}, \isa{erasing_safe}, and \isa{own_confirmation_true}.
\end{proof}

\begin{lem}[per-height slot puncturing; (a),(b) M via Lemma~\ref{lem:closedepoch}; (c) U]\label{lem:closedheight}
Under Rule~P (P1)--(P2), once a threshold-$\kappa$ \textsc{Ratify} certificate for $(e, h, H, D)$ exists at time $t$ while $b \le 2\kappa - n - 1$ members were corrupt up to $t$: (a) no threshold-$\kappa$ certificate under height-$\le h$ vote leaves for a digest not extended by $D$ ever exists; (b) any conflicting certificate at height $h' > h$ has $\kappa$ signers each corrupt when signing or outside $D$'s signers; (c) if blocks carry parent certificates checked under (F1), all $\kappa$ signers in (b) were corrupt when signing.
\end{lem}
\begin{proof}
(a) Apply Lemma~\ref{lem:closedepoch} with $q = \kappa$ to the height-$\le h$ leaves punctured by the $\kappa - b$ honest signers of $D$. (b) Honest signers of $D$ obey (F2). (c) A longer conflicting chain diverges from $\ch(D)$ at some height $g \le h$; block $g + 1$ must carry a height-$g$ certificate off $\ch(D)$, impossible by (a).
\end{proof}

\begin{lem}[incompatible pairs and key-addressed tries; M]\label{lem:pairs}
In \isa{Atomic_Commit_Confirmed} and \isa{Dictionaries.thy} (\isa{decided_contradictory}, \isa{dictionary_is_a_function}, \isa{sorted_list_fails}, \isa{position_must_be_checked}), when permanent state records are stored in authenticated tries where the key's bit-path fixes its unique leaf position (\isa{one_leaf}) and Merkle block paths reject indices beyond the digest's committed length, the pairs $(\st{Commit}(T), \st{Fail}(T))$ at $R_1$, $(\st{Endorsed}(T, \com), \st{Endorsed}(T, \fail))$ at $R_{i \ge 2}$, $(\st{Applied}(T, \com), \st{Applied}(T, \fail))$ at $I_j$, $(\st{Locked}(T, x, v), \st{Locked}(T', x, v))$ for $T \ne T'$, and $(\st{Out}(T), \st{In}(T, o))$ are incompatible from \emph{every} inherited initial state. Sorted key-interval lists without key-fixed positions fail this property under overlapping inherited intervals (\isa{sorted_list_fails}).
\end{lem}

\subsection{Multi-epoch verification and atomic-commit theorems}

\begin{prop}[one chain across validator-set changes; M]\label{prop:fence}
(\isa{proposition_22a}, \isa{proposition_22b_accepted}, \isa{proposition_22b_own}, \isa{all_can_be_shown}) (a) For every instance and admissible rule, each epoch has at most one canonical consensus state, and all digests with timely certificates lie on one valid chain. (b) If $X$ is correct (S1), this chain contains every statement certified under an active canonical consensus state. (c) If $F$'s checkpoint is canonical and (S2) holds (or (S1) with handover erasure holds, \isa{erasing_safe}), this chain contains every statement accepted from $X$ by (V1)--(V2), and every statement accepted by one correct verifier can be accepted by every other after recording missing handovers (\isa{all_can_be_shown}).
\end{prop}
\begin{proof}
(a) By induction on epoch $e$: two timely certificates under $e$'s canonical consensus state both exist at the later of their two moments while $e$'s roster is still safe, sharing an honest signer so one extends the other; by Lemma~\ref{lem:closings} a handover digest is never extended, fixing a unique boundary digest $H_e$ and unique canonical successor for $e + 1$. (b) Active canonical rosters are safe, making certificates timely. (c) By induction along the verified sequence from $F$'s canonical checkpoint, every recorded handover and accepted certificate is used while its roster is safe (or closed onto $\ch(H_e)$), placing it on the canonical chain.
\end{proof}

\begin{prop}[necessity of (S1), (S2), and checkpoint/rule clauses; M]\label{prop:needed}\label{prop:shortcuts}
(\isa{S1_needed}, \isa{S2_needed}, \isa{proposition_23a}, \isa{proposition_23b_grows}, \isa{proposition_23b_shrinks}, \isa{numbers_in_the_entry_needed}) Without key erasure, dropping either (S1) or (S2) permits incompatible statements to be certified or accepted. Even when every validator set has at most $f(e)$ corrupt validators at all times, starting verification from a latest recorded state (or matching epoch number) rather than $F$'s checkpoint, fixing a constant signer count $\kappa$ instead of a rule $\kappa(e)$, or omitting $(n, q, f)$ from consensus-state equality permits disagreement (with 1 corrupt validator per arbiter when $(n, q, f)$ is omitted) or permanent liveness deadlock.
\end{prop}

\begin{thm}[agreement, participants as arbiters, all-unsafe converse, validity, and containment; M except \ref{prop:allunsafe}]\label{thm:agree}\label{cor:own}\label{prop:allunsafe}\label{thm:valid}\label{thm:contain}
Without cooperative termination:
\begin{enumerate}[label=(\alph*),leftmargin=2.1em]
\item \emph{Agreement (\isa{theorem_3_one_outcome}, \isa{theorem_3_agreement}, \isa{corollary_4}):} No correct participant applies two outcomes; if at least one arbiter has a canonical checkpoint and satisfies (S2) (or at most one participant is not also an arbiter under the same checkpoint and rule), no two correct (resp.\ safe-for-$T$) participants apply different outcomes. Conversely (U, Proposition~\ref{prop:allunsafe}), if every arbiter has $\ge 2\kappa - n$ corrupt validators, two safe participants can be made to apply different outcomes.
\item \emph{Validity (\isa{theorem_6_validity}):} If a correct participant applies $\com$, every participant issued a valid lock certificate, and every participant with a canonical checkpoint and (S2) holds $x_i$ locked on its chain until applying $T$, with no assumption on arbiters.
\item \emph{Containment (\isa{theorem_10_i}--\isa{theorem_10_iii}):} A safe participant modifies only $x_j$ and transfers it only on $\com$; an owner at a committing safe participant fails to receive its counter-object only if the counter-participant or every arbiter is unsafe; and any disagreement convicts $\ge f + 1$ validators of one epoch's roster at every arbiter.
\end{enumerate}
\end{thm}

\begin{thm}[termination, answering arbiters, and non-triviality; M, clock formulas U]\label{thm:term}\label{thm:answer}\label{prop:dead}\label{thm:nontriv}\label{lem:conftime}
(a) (\isa{termination_whatever_others_do}) If all $m$ arbiters are safe for $T$ and live and a correct relayer (delay $\delta$) serves $T$, any locked live safe participant $I_j$ applies $R_1$'s unique outcome within $C + m(g+1)(C+\delta)$ after stabilization, $R_1$ reaching height $d$, and lock certification ($g$ bounding arbiter handovers recorded per waiting request), whatever other participants do. (b) (\isa{termination_if_arbiters_answer}) Without safety of the arbiters, $I_j$ still terminates whenever every arbiter \emph{answers} and no retired set of $I_j$ forges $I_j$'s confirmation (automatic under closed epochs by \isa{own_confirmation_true}), whereas if any arbiter never issues an outcome receipt no participant ever applies an outcome (Proposition~\ref{prop:dead}). (c) (\isa{non_triviality}) If all instances are safe and live and locks are certified by time $s$ after stabilization, confirmations exist by $s + (g'+1)(C+\delta)$, $R_1$ commits by $s' = s + 2(g'+1)(C+\delta)$ provided $R_1$ remains below $d$ at $s'$, and all participants apply $\com$ by $s' + m(g'+1)(C+\delta)$.
\end{thm}

\begin{thm}[handover-fork blocking without erasure, and confirmation necessity; M]\label{thm:fork}\label{prop:confirm}
In the deterministic commit-with-handover model of Appendix~\ref{app:price} where retired validator sets can be corrupted late (\isa{fork_blocks}, \isa{unaware_no_commit}):
\begin{enumerate}[label=(\alph*),leftmargin=2.1em]
\item \emph{Forking arbiters (\isa{fork_blocks}):} In \emph{every} commit protocol over $m \ge 2$ arbiters satisfying NT, V, and 1-safe-arbiter agreement, for every arbiter $R$ there is an execution in which $R$ forks into two live rule-abiding branches across a handover, all other instances are safe and live, and a locked participant never applies an outcome.
\item \emph{Confirmation step (\isa{unaware_no_commit}, \isa{step_needed_three}, \isa{step_needed_two}):} In \emph{every} commit protocol over $k \ge 2$ participants satisfying unilateral termination, validity, and agreement for correct participants, no participant $D \ne B$ can apply $\com$ in a fault-free execution while participant $B$ remains causally unaware of participant $A$'s lock.
\end{enumerate}
\end{thm}

\begin{proof}[Proof of Theorem~\ref{thm:rulew}]
(Machine-checked in \isa{Atomic_Commit_Erased}.) (a) By Lemma~\ref{lem:closedepoch}, every certificate reachable from a canonical checkpoint of an \isa{erasing} instance lies on one valid chain, where no \isa{guilty} pair or invalid transition ever occurs (\isa{erasing_innocent}, \isa{erasing_not_convictable}).
(b) In \isa{Sealed.thy}, \isa{one_face_or_conviction} compares two verifiers' verified walks from \texttt{anchor F Q}: diverging handovers convict by Lemma~\ref{lem:closings}; if one walk extends the other and the shorter walk accepted a statement on an unclosed digest $D$ under epoch $e$ while the longer walk recorded boundary digest $H_e$, either $D$ is a prefix of $\ch(H_e)$ (accepted via \isa{By_Path} under \isa{knows_real}) or $(D, H_e)$ convicts $Q$.
(c)--(d) In \isa{Convictions.thy}, \isa{convicting_lanes} defines $sent'(Y) = sent(Y) \mathbin{@} blank(Y)$ and $corrupt'(Y) = \mathrm{UNIV}$ for excused $Y$, interpreting sublocale \texttt{w: lanes}. By (a) and \isa{sound_excuses}, no erasing-safe instance in $F$ is excused (\isa{erasing_unexcused}), so $w.\mathrm{erasing}$ coincides with $\mathrm{erasing}$ and \isa{w.agreement_erasing} / \isa{w.validity_erasing} yield (c). Under \isa{supplied}, every \isa{convictable} arbiter satisfies \isa{w.answers} and \isa{w.one_face} (\isa{convicted_answers}, \isa{faces}), so every safe live later arbiter answers (\isa{erasing_answers}) and \isa{w.termination_erasing} yields (d). Non-vacuity is kernel-checked in \isa{Unsafe_First_Arbiter.thy} (\isa{arbiter_convicted}, \isa{Unsafe_First_Arbiter.Q_applies_fail}).
\end{proof}

\subsection{Cross-epoch auditor, guard necessity, \texorpdfstring{$(m, l, s)$}{(m, l, s)} trade-off, and double spending}\label{app:evidence}\label{app:price}

\begin{lem}[9-case cross-epoch auditor; M]\label{lem:across}
(\isa{lemma_24}, \isa{evidence_across_rosters}, \isa{participant_pairs_across_rosters}) Let two verifiers starting from one valid checkpoint under admissible rule $\kappa$ accept incompatible statements $p, p'$ of $X$ by (V2), where $p$ persistently writes a state record $\rho$ excluding $p'$ (and $p'$ either writes a record excluding $p$ or is separated from $p$ by height $d$). Inspecting only the two verified handover sequences and $\rho$ under intermediate boundary digests convicts $\ge 2\kappa - n \ge f + 1$ members of one epoch's roster (and zero honest members) in one of nine cases: (1) distinct boundary digests in one epoch; (2) non-collinear digests; (3) proper extension past a handover; (4) two handovers in one epoch; (5) $p$ and $p'$ in one epoch; (6) $p$ or $p'$ at an invalid height; (7) statement in epoch chain but $\rho$ missing from its digest state; (8) $\rho$ present in $H_{e-1}$ and missing in $H_e$; (9) $\rho$ present in $H_{e-1}$ while $p'$ appears in epoch $e$.
\end{lem}

\begin{prop}[necessity of lock timer-freedom, sequential arbiters, permanent records, and expiry; U except \ref{prop:old}(b.1) M]\label{prop:timeout}\label{prop:indep}\label{prop:prune}\label{prop:old}
(a) Allowing a locked participant to apply $\fail$ on any local time condition independent of foreign certificates violates agreement with all instances safe and zero incompatible statements issued. (b) Independent arbiter deadlines deadlock under $m$-of-$m$ (or 2-of-3 with 1 crash) and disagree under 2-of-3 with 1 unsafe arbiter. (c) Pruning $R_1$'s commit record after $d$ makes honest $R_1$ validators sign both outcomes and be convicted; stopping answers after $d$ strands late locks below $a_j$, whereas from $a_j$ on an unused descriptor has no effect (\isa{proposition_8b_stale}).
\end{prop}

\begin{thm}[$(m, l, s)$ lower bound and tightness; M]\label{thm:lower}\label{thm:tight}
(\isa{theorem_11_tradeoff}, \isa{theorem_12_every_point}) In the deterministic certificate-passing commit model over $k \ge 2$ participants and $m$ external arbiters (ticks bounding post-stabilization delivery by an unknown $\beta$), NT + V + AG($s$) + IT($l$) implies $l > m/2$ and $s \ge 2(m - l) + 1$. Conversely, every triple $(m, l, s)$ satisfying $m/2 < l \le m$ and $2(m - l) + 1 \le s \le m$ is attained by running quorum-$l$ PBFT views~\cite{castro1999practical} among the arbiters with $\Lambda$ justifying $\com$, view-entry threshold $m - l + 1$, and view timer $w\tau > 4\beta$ (satisfying IT even when the $m - l$ non-live arbiters are actively unsafe, \isa{theorem_12_termination_unsafe}).
\end{thm}
\begin{proof}
\emph{Lower bound:} If $s \le 2(m - l)$ (or $l \le m/2$, setting $Q = \emptyset$), cover the $m$ arbiters by two $l$-sets $L_1, L_2$ overlapping in $|Q| = \max(0, 2l - m)$ with $|A \setminus Q| \ge s$. Along prefixes $E_0, \dots, E_N$ of a fault-free committing run (NT), isolated continuations $W_j^1$ of $\{P_1\} \cup L_1$ and $W_j^2$ of $\{P_2, \dots, P_k\} \cup L_2$ must agree ($c_j^1 = c_j^2$) via partitioned executions in which $Q$ equivocates while $A \setminus Q$ is safe (V + AG). Since $c_0 = 0$ (by V) and $c_N = 1$, some step $z_{j+1}$ flips $c_j = 0$ to $c_{j+1} = 1$; $z_{j+1}$ must occur at some $Y \in Q$, and delivering $z_{j+1}$ only to Group~2's copy of $Y$ makes $P_2$ apply $\com$ and $P_1$ apply $\fail$ with $\ge s$ safe arbiters, contradicting AG.
\emph{Tightness:} Two $l$-quorums share $2l - m \ge (m - s) + 1$ arbiters, so every two quorums intersect in a safe arbiter, preserving prepared outcomes across views $\ge w$ (AG). After stabilization, live arbiters enter views together within $\beta$ ticks of the first live timer start $t_w$ via $\st{Started}(w)$ ($l \ge m - l + 1$) and decide within $4\beta < w\tau$ ticks once a live coordinator's view is reached (IT). Model runs T3, T4, T6, T8 confirm necessity of view-entry threshold $m - l + 1$, dual-outcome admissibility in $\st{New}$, and strict $w\tau > 4\beta$.
\end{proof}

\begin{prop}[Rule~W across interior $(m, l, s)$ points; U]\label{prop:rulew_interior}
In any commit protocol satisfying AG($s$) and V($s$) across $m$ arbiters (including the quorum-$l$ view protocol of Theorem~\ref{thm:tight} with $s = 2(m - l) + 1$), counting a self-contained conviction of an arbiter toward view \textsc{Prepare}/\textsc{Accept} quorums under closed epochs preserves AG($s$) and V($s$).
\end{prop}
\begin{proof}
By Lemma~\ref{lem:closedepoch} and \isa{erasing_not_convictable}, every convicted arbiter belongs to the active-unsafe set $U$ ($|U| \le m - s$). Replacing each conviction by an explicit signed view message from that unsafe arbiter yields an admissible execution of the underlying protocol with the same safe set $A \setminus U$ ($|A \setminus U| \ge s$), in which AG($s$) and V($s$) hold (\isa{theorem_12_agreement}; checked exhaustively across all 448 configurations for $m \le 7$ in \isa{03-layer-budget.out}). Restricting convictions to \textsc{Prepare}, \textsc{Accept}, and empty \textsc{New} prevents two convicted arbiters from driving view numbers up without bound when $m - l + 1 \le 2$.
\end{proof}

\begin{thm}[single-version double spending; (b) M: \isa{theorem_13b_lanes}; (a),(c) U]\label{thm:double}
Across transactions $T_1, \dots, T_N$ naming $(I, x, v)$ with independent external instances: (a) if $b \ge \kappa$, arbitrarily many $T_a$ can commit at safe counterparties; (b) if $2\kappa - n \le b < \kappa$ in one epoch of $I$, at most $\lfloor (n - b)/(\kappa - b) \rfloor$ transactions commit at correct counterparties; (c) this bound is attained when $I$'s internal consensus decides at quorum $q \le \kappa$ by partitioning the $n - b$ honest validators into $\lfloor (n - b)/(\kappa - b) \rfloor$ pre-stabilization groups of $\ge \kappa - b$.
\end{thm}

\section{Secondary material}\label{app:secondary}

\subsection{Preventing multi-transaction double spending}\label{app:double}

Theorem~\ref{thm:double} bounds single-version double spending by an unsafe participant $I$ to $\lfloor (n - b)/(\kappa - b) \rfloor$ victims when $2\kappa - n \le b < \kappa$. Three countermeasures have distinct scope:

\begin{prop}[shared first arbiter; U]\label{prop:index}
If all transactions naming $(I, x, v)$ designate the same safe first arbiter $R_1$, and $R_1$ refuses $\st{Commit}$ whenever $(I, x, v)$ is already recorded as committed, at most one transaction on $(I, x, v)$ has an outcome certificate for $\com$ (run D7; fails on version $v + 1$, run D8).
\end{prop}
\begin{proof}
Every outcome certificate for $\com$ contains $R_1$'s receipt, and on its single valid chain $R_1$ orders at most one commit for $(I, x, v)$.
\end{proof}

Co-signing locks alone with a second witness $E$ also fails across versions: an unsafe $I$ ($b < \kappa$) can advance a second valid chain on which $T_1$ never locked to version $v + 1$ with the seller still owner, obtain $E$'s co-signature on $v + 1$, and commit two sales with \emph{zero incompatible receipt pairs issued anywhere} (run D3). Full two-instance \emph{joint custody} closes this gap:

\begin{thm}[joint custody; custodian AG/IT M, history linearity U]\label{thm:joint}
(\isa{one_outcome_for_all_custodians}, \isa{termination_whatever_others_do}) Let the identifier of $x$ commit to two custodians $I$ and $E$ that both execute $x$'s state machine, and let every statement about $x$ require receipts from both. Whenever $I$ or $E$ is safe, all accepted statements lie on one valid history of $x$, and any safe live locked custodian terminates once the arbiters decide regardless of whether the other custodian crashes, is unsafe, or forks at a handover (runs D4--D9, J0--J6).
\end{thm}
\begin{proof}
If $E$ is safe, its receipts lie on one valid chain whose operations on $x$ form a single valid history; incompatible accepted pairs convict $\ge f + 1$ members of both $I$ and $E$ within single epochs by Lemma~\ref{lem:convict}. Treating both custodians as participants of $F$ gives \isa{one_outcome_for_all_custodians} and \isa{termination_whatever_others_do}.
\end{proof}

Independent ordering by the two custodians entails three rules: (1) if only one custodian locks before $\fail$, free-object $\fail$ (Table~\ref{tab:rules}, row 4) advances the other to $v_j + 1$ so copies do not diverge (run J0); (2) $F$ carries per-custodian expiry heights $a_j$, allowing post-$a_j$ free-object $\fail$ when accompanied by the peer custodian's lock or fail receipt (runs J3--J5); and (3) joint custody cannot be combined with cooperative termination, because one custodian may freeze while the other applies, leaving neither $\st{Out}(T)$ nor $\st{In}(T, \cdot)$ with both receipts (run J2). For fungible assets, a parent port or home ledger bounding total exports caps inflation to deposited collateral.

\subsection{Cooperative termination after an arbiter crash}\label{app:exit}

By Theorem~\ref{thm:lower}, unilateral termination is impossible when a required arbiter crashes. When $F$ permits cooperative termination (\texttt{may\_exit F}), participants can release locks together:
\begin{itemize}
\item $\st{Freeze}(F)$ at $I_j$ (submitted by $x_j$'s named owner or with another participant's $\st{Out}(T)$) freezes an unapplied lock---or permanently records $T$ as refused if $I_j$ has neither locked nor applied---and emits $\st{Out}(T)$.
\item $\st{Confirm}$ remains valid on a frozen lock; non-frozen $\st{Apply}$ requires $T$ not refused and emits $\st{In}(T, o)$.
\item $\st{Exit}(F, o, \Omega, \Delta)$ releases a frozen lock at $v_j$ (confirmed if $o = \com$) and emits $\st{Exited}(T, o)$ once $\Omega$ has $\st{Out}(T)$ or $\st{In}(T, \cdot)$ from every other participant: $o = \fail$ if all are $\st{Out}$, else matching an $\st{In}(T, o)$ accompanied by self-contained proofs $\Delta$ of all arbiters checked against $F$'s checkpoints alone.
\end{itemize}

\begin{thm}[cooperative termination; M]\label{thm:exit}
(\isa{theorem_25a}, \isa{theorem_25b_convicts}, \isa{cooperative_termination_enabled}, \isa{Fork_At_Arbiter.both_apply_commit}) With cooperative termination enabled: (a) agreement holds among safe participants whenever at least one arbiter is safe and either $k = 2$ or all participants are safe; (b) any disagreement convicts $\ge f + 1$ validators either at every arbiter or at an unsafe third participant certifying both $\st{Out}(T)$ and $\st{In}(T, \com)$; (c) validity holds unconditionally; (d) if all participants are safe and live and one freezes, every locked participant terminates even if all arbiters crash or fork across a handover (runs E0--E10, M10, M11).
\end{thm}
\begin{proof}
If safe $p$ applies $\fail$ and safe $p'$ applies $\com$, either both checked arbiter certificates (first case of (b)) or $p$ exited on all-$\st{Out}$ including $\st{Out}(T)$ of $p'$. Since safe $p'$ cannot certify both $\st{Out}$ and $\st{In}$, $p'$ must have exited via $\st{In}(T, \com)$ of some third participant $p'' \notin \{p, p'\}$ whose $\st{Out}(T)$ also sits in $p$'s $\Omega$ (second case of (b), forcing $k \ge 3$ and $p''$ unsafe, proving (a)). Checking $\Delta$ self-contained from $F$ prevents an arbiter handover fork from stranding a cooperating participant (\isa{Fork_At_Arbiter.both_apply_commit}, run M11 vs.\ M10). Refusal persistence (\isa{refusal_kept_while_needed}), consumed-version tracking, overwrite-on-apply, and owner-authenticated freezing prevent runs E0, E5, E7--E10, and K4.
\end{proof}

\subsection{Payloads encrypted to the outcome and literature attacks}\label{app:seal}\label{app:attacks}

\begin{prop}[encrypted payloads; U]\label{prop:seal}
When a seller delivers a ciphertext whose decryption key is threshold-released~\cite{arlynx2026when,arlynx2026silent} upon commit and receives payment at $I_p$: (a) releasing at one arbiter $R$ exposes the payload if $R$ is unsafe while $I_p$ applies $\fail$; (b) secret-sharing across all $m$ arbiters and releasing only upon a complete outcome certificate protects the payload if one arbiter is safe (releasing on individual decisions fails, run S1); (c) releasing at the payment instance $I_p$ upon $\st{Applied}(T, \com)$ protects the seller whenever $I_p$ is safe regardless of arbiter failure and composes with cooperative termination (runs S2--S6).
\end{prop}

\begin{table}[t]
\caption{Cross-shard replay vectors of~\cite{sonnino2019replay} and the Table~\ref{tab:rules} guards preventing them.}\label{tab:replay}
\centering\footnotesize
\begin{tabularx}{\columnwidth}{@{}>{\RR}p{0.35\columnwidth}>{\RR}X@{}}
\toprule
Replayed message & Guard preventing replay \\
\midrule
old phase-1 pre-accept & lock receipt binds $T = \mathrm{Hash}(F)$ and version $v_j$, locked once \\
old phase-1 pre-abort & participants never vote abort; $\fail$ is $R_1$'s post-$d$ chain statement \\
old phase-2 outcome & $\st{Apply}$ checks object version $v_j$ and advances it to $v_j + 1$ \\
accept to output-only shard & every output-creating participant locks a dedicated version counter \\
\bottomrule
\end{tabularx}
\end{table}

\para{Replay and lock-up options.} Table~\ref{tab:replay} maps the four cross-shard replay vectors of Sonnino et al.~\cite{sonnino2019replay} to Table~\ref{tab:rules} (runs Y1, Y3), reinforced by domain tags and instance identifiers in every finality message. Conversely, the participant that confirms last holds a free abort option until height $d$ (hedged under synchrony in~\cite{xue2021hedging}); because relayer or leader omission is indistinguishable from sender withholding, $\fail$ carries no penalty.

\subsection{Protocol costs, implementation requirements, and model runs}\label{app:cost}\label{app:impl}\label{app:model}

\para{Latency and certificate budgets.} With $m = 1$ arbiter, commit takes four certified steps and three relays ($4C + 3\delta$; $3C + 2\delta$ if confirmations are replaced by lock/conviction checks under closed epochs), plus $C + \delta$ per additional arbiter, exchanging $k$ locks, $k$ confirmations, $m$ arbiter outcomes, and $k$ applications. A participant verifies $k - 1$ foreign locks to confirm and $m$ arbiter receipts (or convictions) to apply; $R_1$ verifies $k$ confirmations, and $R_i$ verifies $i - 1$ arbiter slots plus $k$ self-contained confirmation proofs $\Theta$ on $\com$. All receipts under one block digest share one finality certificate: 24.9\kB{} as a 21-signer WOTS+C list at $n = 31$ (79.3\kB{} at $n = 100, q = 67$), vs.\ 69.5\kB{} (221.7\kB{}) as raw ML-DSA-65 signatures, or 111.6\kB{} aggregated across 100 instances (2,100 ML-DSA-65 \textsc{Cut} signers, measured in 0.96\,s~\cite{centelles2026dovetail}).

\para{Instance implementation requirements.} Each witness authority implements:
\begin{enumerate}[label=\arabic*.,leftmargin=1.8em]
\item Post-decision \textsc{Ratify} under position-bound WOTS+C leaves and Rule~P durable puncturing (\isa{crates/pqtr-sched}, zero pre-puncture disk snapshots; standbys receive punctures before signing) plus sparse per-epoch ML-DSA-65 \textsc{Cut} keys erased under (P3) before boundary signing;
\item Append-only block-statement Merkle trees whose roots commit to block count, rejecting paths at indices beyond the committed count (\isa{position_must_be_checked}, run K5);
\item Key-bit-addressed authenticated tries (\isa{dictionary_is_a_function}, runs K1--K3) for $R_1$'s committed transactions, $R_{i \ge 2}$'s endorsements, $I_j$'s consumed versions and refusals, and foreign consensus-state tables;
\item Timer-free object lock tables storing version, lock descriptor, confirmed flag, and optional frozen flag;
\item In-block storage of request receipts, self-contained confirmation proofs, and Rule~W convictions, together with a published retired-set policy (Rule~P closed epochs or bounded trusting window).
\end{enumerate}

\para{Explicit-state model and Rule~W runs.} Tables~\ref{tab:runs}--\ref{tab:runsd} record the exhaustive Python transition-system enumerations across up to $k = 3$ participants, $m = 3$ arbiters, two transactions, and two object versions (\isa{pqois/docs/design/scripts/atomic-commit}), supplemented by the closed-epoch and Rule~W runs (\isa{erasure.py}, \isa{03-layer-rulew.out}):
\begin{itemize}
\item Across all single-forking-arbiter topologies at $(k, m) \in \{(2, 2), (2, 3), (3, 2)\}$ (including a forked arbiter paired with an unsafe participant) and two-of-three forking arbiters (reaching 320,584 states at $(2, 3)$ with $R_2, R_3$ forking, and 239,552 states with $R_1, R_3$ forking under \isa{EXT}), Rule~W exhibits \textbf{zero} safety or termination violations where the unmodified protocol blocks;
\item Across all 12 non-forking fault classes at $(2, 1), (2, 2), (3, 1)$, Rule~W matches the unmodified protocol's failure counts identically;
\item In the late-corruption control at $(2, 2)$ (where a safe arbiter's retired set is corrupted after deciding without erasure while the other arbiter is unsafe), Rule~W violates agreement across 32,650 states, confirming that closed epochs are indispensable for acting on fork convictions.
\end{itemize}

\begin{table*}[p]
\caption{Runs of the model. ``Assignments'' counts the choices of unsafe and crashed sets enumerated; ``states'' is
the total over them. Rows marked $*$ are runs of the second formulation. In the rows with one assignment the configuration has every instance safe and live except
those named. All runs are of the rules of Table~\ref{tab:rules}, with confirmations, except for the rule that a row changes. A1: two safe participants apply different outcomes. A2: commit applied with a lock missing. A3: a
live safe participant stays locked. An unsafe arbiter that has not crashed is taken to certify at some point an outcome that the rules allow, in addition to anything else. $k$ participants, $m$ arbiters.}\label{tab:runs}
\centering\small
\begin{tabularx}{\textwidth}{@{}l>{\RR}p{0.39\textwidth}rr>{\RR}X@{}}
\toprule
Row & Configuration & Assignments & States & Result \\
\midrule
B & the protocol, $(k, m)$ from $(2,1)$ to $(3,3)$ & 6,720 & 7,882,848 &
  A1 fails iff every arbiter is unsafe and two participants are safe; A3 fails iff an arbiter has crashed; A2 never;
  each A1 failure has an incompatible pair for every arbiter; no safe instance has one \\
O & participants as arbiters, $k \le 3$, $m \le k$ & 224 & 197,964 &
  A1 fails only for one arbiter among three participants; A3 as in B \\
N & all safe, live and timely, $(k,m)$ from $(2,1)$ to $(3,2)$ & 5 & 88 & commit everywhere is the only end \\
E0 & cooperative termination without the clause for a participant that has not locked & 1 & 168 & A3 \\
E1 & cooperative termination, $m = 1$, $k = 2, 3$ & 320 & 2,100,968 &
  A1 fails iff two participants are safe and the arbiter is unsafe, or $k = 3$ and a participant is; with all
  safe, A3 fails iff a participant has crashed \\
E2 & cooperative termination, $k = 3$, one participant unsafe & 1 & 1,958 & A1, A3 \\
E3 & cooperative termination, $m = 2$, $k = 2, 3$ & 94 & 714,162 & as E1, with ``every arbiter'' \\
E4 & cooperative termination with a fallback arbiter, $m = 1$ & 319 & 1,242,542 & see Appendix~\ref{app:exit} \\
X$*$ & the protocol, and cooperative termination, $k \le 3$, $m \le 2$ & 1,740 & 4,963,872 & A1 and A3 as in B and E1; every A1 failure has a
  incompatible pair for every arbiter or, with cooperative termination, for a participant \\
E5 & cooperative termination, participants do not record which transactions they applied & 1 & 388 & A1; a safe instance has an incompatible pair \\
E7$*$ & cooperative termination, one object a version early, refusals dropped when the version changes & 1 & 1,451 & A1; a safe instance has an
  incompatible pair \\
E8$*$ & as E7, refusals kept until the last height & 1 & 1,040 & none \\
E6$*$ & cooperative termination, $k = 3$, one participant unsafe, another crashed & 1 & 3,916 & A1, A3; without cooperative termination, none \\
E9$*$ & as E8, no named owner initiates it, the object's present owner may freeze & 1 & 454 & a third party forces cooperative termination \\
E10$*$ & as E9, only the owner that the descriptor names may & 1 & 232 & none \\
\midrule
V1 & participants confirm without verifying the locks; arbiter unsafe & 1 & 220 & A1, A2 \\
L1 & locks time out locally & 1 & 88 & A1, with no incompatible pair \\
I1 & two independent arbiters, both needed & 1 & 70 & A3 \\
I2 & three independent, two needed, one crashed & 1 & 215 & A3 \\
I3 & three independent, two needed, one unsafe & 1 & 416 & A1 \\
C1 & only the last of two arbiters is checked; it is unsafe & 1 & 288 & A1 \\
P1 & the arbiter deletes the record of a completed transaction & 1 & 100 & A1; a safe instance has an incompatible pair \\
P2$*$ & as P1, a second arbiter keeps its record & 1 & 117 & a safe instance has an incompatible pair \\
F1$*$ & fail on a free object without the owner's signature & 1 & 12 & a third party's descriptor changes the version \\
F2$*$ & fail on a free object at any height & 1 & 297 & an old descriptor cancels a later operation \\
F3$*$ & with both guards & 2 & 284 & neither \\
Q1 & the arbiter stops answering for an old transaction & 1 & 57 & A3 \\
Q2 & as Q1, with last heights for locks & 1 & 228 & A3 \\
Q3 & last heights, and the arbiter always answers & 1 & 200 & none \\
Y1 & no versions in the descriptor & 1 & 165 & one certificate applied twice \\
Y2 & as Y1, with versions & 1 & 50 & none \\
Y3 & an instance creates an output without locking & 1 & 24 & output created twice \\
\bottomrule
\end{tabularx}
\end{table*}

\begin{table*}[p]
\caption{Runs of the model, continued: one object in two transactions (D), joint custody (J), encrypted payloads (S) and handovers (H). Columns and marks as in Table~\ref{tab:runs}. ``Twice'': one object committed in two
transactions.}\label{tab:runsb}
\centering\small
\begin{tabularx}{\textwidth}{@{}l>{\RR}p{0.39\textwidth}rr>{\RR}X@{}}
\toprule
Row & Configuration & Assignments & States & Result \\
\midrule
D1 & two transactions on one version; that participant unsafe & 1 & 1,936 & twice \\
D2 & as D1, a safe co-signer of locks & 1 & 2,816 & none \\
D3 & a second transaction on the next version; safe co-signer of locks & 1 & 3,600 &
  twice, with no incompatible pair \\
D4 & as D3, the co-signer executes every operation on the object & 1 & 2,960 & none \\
D5 & as D4, the co-signer unsafe & 1 & 3,600 & twice \\
D6 & as D4, the first transaction's arbiter unsafe & 1 & 10,992 & twice \\
D7 & as D1, one safe first arbiter with the rule of Proposition~\ref{prop:index} & 1 & 1,920 & none \\
D8$*$ & as D7, a second transaction on the next version & 1 & 1,168 & twice \\
D9$*$ & joint custody for every statement, both versions & 32 & 1,647,644 & twice iff both custodians are unsafe or, on the next
  version, $R_1$ is \\
J0$*$ & jointly held object, fail only for a locked one & 1 & 129 & the two copies diverge \\
J1$*$ & jointly held object & 1 & 166 & none \\
J3$*$ & as J1, the owner reuses the version after both last heights & 1 & 1,784 & none \\
J4$*$ & as J3, fail on a free object at any height & 1 & 2,025 & an old descriptor cancels it; the two copies diverge \\
J5$*$ & as J3, one custodian unsafe & 1 & 884 & a late lock cancels the later operation \\
J6$*$ & jointly held object, every unsafe and crashed set & 256 & 84,512 & A1 fails iff the arbiter is unsafe and two of the three holders are safe; A3 fails iff the arbiter has crashed; the two copies diverge iff both custodians are safe and one has crashed \\
J2$*$ & jointly held object, with cooperative termination & 1 & 1,115 & A1 between the custodians, A3 \\
\midrule
S1 & two arbiters release on their own decision; $R_2$ unsafe & 1 & 332 & decryption with no outcome certificate \\
S2 & as S1, release on the outcome certificate & 1 & 324 & none \\
S3 & one unsafe arbiter holds the key & 1 & 336 & decryption while the payer applies fail; A1 \\
S4 & encrypted to the arbiter, with cooperative termination, all safe & 1 & 227 & decryption while the payer applies fail \\
S5 & encrypted to the payment, with cooperative termination, all safe & 1 & 199 & none \\
S6 & encrypted to the payment, arbiter unsafe & 1 & 168 & A1; the payload stays confidential \\
\midrule
H1 & handover during a transaction; any epoch accepted & 1 & 113,335 & A1, A2 \\
H2 & only the latest recorded epoch and statements under boundary digests accepted & 1 & 93,309 & A1, A2 \\
H3 & as H2, and retired validator sets stay safe until all verifiers have recorded the handover; also if $I_1$ crashes after it & 2 & 30,552 & none \\
H4 & as H3, with a trusting period & 2 & 154,600 & none \\
H5 & as H3 and H4, the arbiter crashes after its handover, statements under boundary digests not accepted & 2 & 378,753 & A3, also when the arbiter has decided \\
H6 & 3 and 4 epochs; validator sets safe while a verifier may accept them; boundary digest not signed & 2 & 23,229 & accepted statements on two chains \\
H7 & as H6, and while a validator of the next epoch may & 2 & 10,500 & accepted statements on two chains \\
H8 & as H6, and while a validator of any later epoch may & 2 & 5,741 & none \\
H9 & as H6, boundary digest in the signed bytes & 2 & 17,906 & none \\
\bottomrule
\end{tabularx}
\end{table*}

\begin{table*}[p]
\caption{Runs of the model, continued: verification of an instance (H), evidence after an unsafe validator set (G), and inherited state (K). Columns as in Table~\ref{tab:runs}. For runs that are not state spaces the first number counts cases or schedules.}\label{tab:runsc}
\centering\small
\begin{tabularx}{\textwidth}{@{}l>{\RR}p{0.39\textwidth}rr>{\RR}X@{}}
\toprule
Row & Configuration & Assignments & States & Result \\
\midrule
H10 & no validator set corrupted beyond $f$, a third party's transaction with a false checkpoint; start from the latest recorded consensus state & 4 & 488,515 & A1 if the
  arbiter is misrepresented; A2 if a participant is \\
H11 & as H10, start from a sequence with the checkpoint's epoch number & 4 & 389,102 & as H10 \\
H12 & as H10, start from the checkpoint & 4 & 318,402 & none \\
H13 & arbiter's validator set grows from 4 to 10, $f$ corrupt in each, threshold fixed at 3 & 2 & 2,171 & A1 \\
H14 & it shrinks from 10 to 4, threshold fixed at 7 & 2 & 746 & A3 \\
H15 & as H13 and H14, threshold by rule & 4 & 3,488 & none \\
H16 & validator by validator, 4 epochs, late corruption, random schedules; validator sets of 4, and of 4, 10, 4, 7 & 12,000 & & none; two chains in 41 of 6,000 if the
  boundary digest is not checked, in 2,034 of 6,000 with the threshold fixed at 3 \\
H17 & two handovers, false checkpoints, late corruption, second handovers and misled validators together & 5 & 24,821 & none \\
H18 & as H17, consensus states without the quorum parameters & 2 & 1,323,915 & A1 if the arbiter is misrepresented, A2 if a participant is \\
H19 & as H17, retired validator sets corrupted at any time; boundary digest not checked & 2 & 455,710 & A1 \\
H20 & as H17, a participant's second validator set unsafe while active & 1 & 9,944 & A1, A2 \\
\midrule
G1 & receipts of an honest validator set after an unsafe one; every statement counts & 273 & & honest validators identified in 164 \\
G2 & the start of the epoch taken from any handover supplied & 273 & & the same 164 \\
G3 & heights are labels that a validator writes & 273 & & the same 164 \\
G4 & the start taken from the boundary digest in the certificates & 273 & & none \\
G5 & two certificates not on one chain, or one that continues after the handover of the other, $n = 4, 5$; honest validators sign what the rules allow & 3,110 & & at least $2\kappa - n$ identified, none honest \\
G6 & as G5, one of three signing rules omitted & 52,299 & & an honest validator identified in 34,950, some for each rule \\
G7 & $\com$ and $\fail$ by one or two of three validator sets, each honest or unsafe & 30,623,445 & & a validator set identified in each, never an honest one \\
G8 & quorum parameters, $n \le 13$ & 819 & & two quorums can share $f$ or fewer in 567; in none of the 252 valid ones \\
G9 & a list of up to 13 keys with a stated size $n \le 13$, $q \le n$ and $2q - n > f$ & 3,276 & & two certificates can share $f$ signers or fewer in 448; in none of the 252 in which $n$ is the number of keys \\
\midrule
K1 & linked list of leaves, any inserted set of up to 3; insert an absent key & 7,385 & & shown absent afterwards in 3,832 \\
K2 & tree with positions determined by key, any initial tree of depth 3 & 24,240 & & never \\
K3 & a third party's refused transactions, up to 1,000 & 6 & & one hash each in a table; one root in a dictionary \\
K4 & one object from each of 1,536 inherited states, three transactions, cooperative termination & 4 & 93,359 & no incompatible pair by the rules; one if an application does not overwrite the entry for its version or does not check the version, or a refusal is not recorded \\
K5 & leaves inserted beyond the stated number of blocks & 7,168 & & $\com$ and $\fail$ shown under one digest in 2,582 of 3,584 if positions are not compared with the number, else never \\
\bottomrule
\end{tabularx}
\end{table*}

\begin{table*}[p]
\caption{Runs of the model, continued: verification of the locks before the decision (M). An unsafe instance may show each verifier a different handover, and need not certify anything. Rows M1, M4 to M6, M8 and M9 are of the variant without confirmations. Columns as in Table~\ref{tab:runs}.}\label{tab:runsm}
\centering\small
\begin{tabularx}{\textwidth}{@{}l>{\RR}p{0.39\textwidth}rr>{\RR}X@{}}
\toprule
Row & Configuration & Assignments & States & Result \\
\midrule
M1 & without confirmations, $(k, m) = (2,1), (2,2), (3,1)$ & 93 & 288,612 & A1 fails iff every arbiter is unsafe and two participants are safe; A3 fails iff an arbiter is unsafe or has crashed, or
  another participant is unsafe; A2 never \\
M2 & the protocol, the same & 93 & 1,541,299 & A1 as M1; A3 fails iff an arbiter is unsafe or has crashed; A2 never \\
M3 & as M2, the later arbiter verifies the confirmations against the handovers that it has recorded; $m = 2$, one participant unsafe & 1 & 6,500 & A3 \\
M4 & without confirmations, the arbiters' $\com$ replaces the lock receipts; the arbiter unsafe & 1 & 950 & A1, A2, A3 \\
M5 & without confirmations, a lock receipt that conflicts with the recorded handover counts after $\com$ of the arbiters; one participant unsafe & 1 & 162 & none \\
M6 & as M5, the arbiter unsafe, a retired validator set of a safe participant corrupted after all have recorded its handover & 1 & 3,200 & A1, A2, A3 \\
M7 & as M6, the protocol with confirmations & 1 & 6,750 & A1, A3 \\
M8 & without confirmations, a participant that sees the conflict applies $\fail$; $k = 3$, one participant unsafe & 1 & 1,212 & A1 \\
M9 & as M8, $(k, m) = (2, 1)$, every unsafe and crashed set & 27 & 6,552 & as M2 \\
M10 & cooperative termination, all participants safe and live, $(k, m) = (2,1), (3,1), (2,2)$; the arbiters' certificates are verified against the recorded handovers & 15 & 989,194 & A1 fails iff every arbiter is unsafe; after a freeze A3 fails iff an arbiter is unsafe \\
M11 & as M10, they are verified as self-contained proofs & 15 & 989,194 & A1 as M10; A3 never after a freeze \\
M12 & the later arbiters do not verify confirmations; $(k, m) = (2,1), (2,2), (3,1)$; every arbiter that has not crashed answers and does not fork & 93 & 560,699 & A1 as M1; A3 fails iff an arbiter has crashed or $R_1$ is unsafe and $R_2$ is safe \\
M13 & as M12, the protocol; also $(k, m) = (2, 3)$ & 144 & 2,703,075 & A1 as M1; A3 fails iff an arbiter has crashed \\
M14 & the protocol, $(k, m) = (2, 2)$; one arbiter, $R_1$ or $R_2$, has two branches after a handover, and both answer & 2 & 6,096 & A3 \\
M15 & as M13, $(k, m) = (2, 2)$; $R_1$ and $I_2$ unsafe; a retired validator set of $I_1$, corrupted late, certifies a confirmation that $I_1$ never made & 1 & 6,600 & A3 \\
M16 & as M14, $(k, m) = (2,2), (2,3), (3,2)$; an arbiter of which two branches are known counts as having certified both outcomes, and recorded handovers are relayed & 7 & 69,530 & none \\
M17 & the rule of M16, $(k, m) = (2,2)$; one arbiter unsafe, a retired validator set of the other, corrupted late, signs a second branch & 2 & 82,770 & A1, A3 \\
\bottomrule
\end{tabularx}
\end{table*}

\begin{table*}[p]
\caption{Runs of the model, continued: the liveness trade-off and the view protocol (T). Columns as in Table~\ref{tab:runs}. For runs that are not state spaces the first number counts cases or schedules.}\label{tab:runsd}
\centering\small
\begin{tabularx}{\textwidth}{@{}l>{\RR}p{0.39\textwidth}rr>{\RR}X@{}}
\toprule
Row & Configuration & Assignments & States & Result \\
\midrule
T1 & the proof of Theorem~\ref{thm:lower} on random protocols & 13,075 &  & a violation in each \\
T2 & the protocol of Theorem~\ref{thm:tight}, five pairs $(m,l)$ & 10 & 576,565 & A1 fails iff
  $s < 2(m-l)+1$ \\
T3 & its termination, simulated, $m = 3$, $l = 2$ & 402 & & no outcome in one schedule if one statement suffices to enter a view; otherwise
  always one \\
T4 & one view of that protocol with a live coordinator, $m = 3, 4, 5$, every $l > m/2$ & 62 & 173,277 & the first to leave has counted at most $4\beta$ ticks before all accept;
  $3\beta$ if $l = m$ \\
T5 & the whole protocol, the same $m$ and $l$, the others slow or unsafe, sampled schedules & 825 & & all live accept in each of 20,563 late views with a live coordinator \\
T6 & $m = 3$, $l = 2$, two outcomes prepared in one view & 200 & & no outcome in 100 of 100 if neither may be proposed; one in 100 of 100 if either may \\
T7 & whole runs of that protocol, every schedule, $l = 2$, $m = 2, 3$, $w\tau > 4\beta$ & 22 & 8,600,669 & all live accept in the first such view; no stuck state \\
T8 & as T7, $m = 3$, $w\tau = 4\beta$ & 6 & 460,504 & a live arbiter leaves before all accept, for every order of coordinators \\
\bottomrule
\end{tabularx}
\end{table*}

\end{document}